\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in,footskip=30pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,bm}
\usepackage{microtype,enumitem,booktabs,tabularx,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[labelfont=bf,font=small,labelsep=period]{caption}
\usepackage[round,authoryear]{natbib}
\definecolor{ink}{RGB}{24,65,91}
\definecolor{pine}{RGB}{0,94,86}
\definecolor{rust}{RGB}{151,64,27}
\usepackage[colorlinks,linkcolor=ink,citecolor=pine,urlcolor=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Causal Identification and Faithfulness in Models with Feedback},pdfauthor={Xuyang Peng}}
\setlist{leftmargin=*,topsep=.35em,itemsep=.26em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\ind}{\mathrel{\perp\!\!\!\perp}}
\newcommand{\nind}{\mathrel{\not\!\perp\!\!\!\perp}}
\newcommand{\sg}{\mathrel{\perp^{\sigma}}}
\newcommand{\doop}{\operatorname{do}}
\newcommand{\pa}{\operatorname{pa}}
\newcommand{\an}{\operatorname{an}}
\newcommand{\scs}{\operatorname{sc}}
\newcommand{\cdist}{\operatorname{cd}}
\newcommand{\tv}{\mathrm{TV}}
\newcommand{\ip}{\mathbf 1}
\newcommand{\RR}{\mathbb R}
\newcommand{\TT}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\Law}{\mathcal L}
\newcommand{\D}{\mathcal D}
\newcommand{\K}{\mathcal K}
\newcommand{\A}{\mathcal A}
\newcommand{\U}{\mathcal U}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\tr}{tr}
\tikzset{graph/.style={>=Stealth,semithick,baseline=(current bounding box.center)},
vertex/.style={draw=ink,circle,minimum size=21pt,inner sep=1pt,fill=ink!4},
fixed/.style={draw=rust,rectangle,minimum size=20pt,inner sep=1pt,fill=rust!5},
hidden/.style={<->,dashed,pine,thick}}
\title{\bfseries Causal Identification and Faithfulness\\in Models with Feedback}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Given several experiments on a directed mixed graph with feedback, when do they determine a conditional effect? We give a polynomial graphical criterion when each experiment reports the joint law of all variables left free. After exchanging eligible observations for actions, each relevant consolidated district must be recoverable from some single experiment. Different districts may use different experiments. We prove necessity by constructing two models on the original graph that agree in every supplied regime. Overlapping cycles implement inclusion--exclusion, and a private random input prevents the discrepancy from disappearing on conditioning. The criterion holds for positive finite modular models with unrestricted alphabets and, under product overlap, for real models with unique solutions under every intervention.

For observational data this proves completeness of the generalized ID algorithm of Forr\'e and Mooij. On a directed cycle of length at least three with independent errors, a positive binary observational law determines all perfect interventions even with multiple solutions. We also prove the collapsed-graph conjecture of Spirtes using smooth scalar contractions with independent Gaussian errors. We establish typical $\sigma$-faithfulness in total variation for attainable laws and almost sure faithfulness under small smooth perturbations in a class of uniformly invertible Lipschitz equations.
\end{abstract}
\tableofcontents
\section{Introduction}

A laboratory can set $A$ or $C$ and measure everything else. It wants to predict the response to setting both. In the graph on the left of Figure~\ref{fig:opening}, each experiment breaks a different feedback loop through $B$. Even if the laboratory also knows the observational distribution, it may have no way to determine the law of $B$ when both loops are broken. On the right we ask for the law of $Y$ given $B$ in the joint experiment. Here one can arrange that even the two target marginals agree, while the conditional laws differ.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[graph]
\node[fixed] (a) at (0,0) {$A$};
\node[vertex] (b) at (1.65,0) {$B$};
\node[fixed] (c) at (3.3,0) {$C$};
\draw[->] (a) to[bend left=17] (b);
\draw[->] (b) to[bend left=17] (a);
\draw[->] (b) to[bend left=17] (c);
\draw[->] (c) to[bend left=17] (b);
\draw[->] (a) to[bend right=42] (c);
\end{tikzpicture}\hspace{.14\textwidth}
\begin{tikzpicture}[graph]
\node[fixed] (a) at (0,0) {$A$};
\node[vertex] (b) at (1.65,0) {$B$};
\node[fixed] (c) at (3.3,0) {$C$};
\node[vertex] (d) at (1.65,1.15) {$D$};
\node[vertex] (y) at (3.3,1.15) {$Y$};
\draw[->] (a) to[bend left=17] (b);
\draw[->] (b) to[bend left=17] (a);
\draw[->] (b) to[bend left=17] (c);
\draw[->] (c) to[bend left=17] (b);
\draw[->] (a) to[bend right=42] (c);
\draw[->] (d) -- (b);
\draw[->] (d) -- (y);
\end{tikzpicture}
\caption{Two single-variable experiments and a joint treatment. Squares mark the treatment vertices. In the second graph the common parent $D$ makes conditioning on $B$ informative about $Y$. Section~\ref{sec:conditional} gives the two models.}
\label{fig:opening}
\end{figure}

The example separates three issues. Which variables can be treated as a unit during identification? Can two experiments together resolve an ambiguity that neither resolves alone? And can conditioning eliminate that ambiguity? The first issue leads to an existing graph algorithm. The other two require a construction on the original feedback system.

\paragraph{From separation to identification.}
In a directed acyclic graph (DAG), a path criterion, $d$-separation, describes the conditional independences common to all structural models on the graph. In a nonlinear feedback system a return through a conditioned variable can create dependence. \citet[Section~4]{Spi95} proposed replacing each strongly connected component by a complete acyclic graph and extending incoming arrows to every vertex of that component. After Theorem~5 he conjectured necessity of separation in this collapsed graph for universal conditional independence. In modern terminology the criterion is $\sigma$-separation \citep{FM17,FM18,MC20}. \citet[Appendix~A.3]{BvDM} relate the conjecture explicitly to the completeness question for this criterion.

A second question asks whether measurements under one set of interventions fix the law under another. For example, an effect is identifiable from observation if all models with the specified graph and observational law give the same effect. In models with independent exogenous roots and compatible solution functions for loops, \citet[Section~9]{FM20} gave a generalized ID algorithm. Its crucial step treats variables linked by feedback or latent confounding as a single \emph{consolidated district}. They proved the recovery direction and left completeness as a question. A failure of the recursion describes a graph obstruction. To prove completeness one must realize the obstruction by two models that agree on the entire observed law.

\paragraph{Main result.}
Theorem~\ref{thm:main} characterizes conditional identification from any finite list of full experimental kernels. The available experiments may cut the same feedback component in incompatible ways. One first exchanges all eligible conditioning variables for interventions, using $\sigma$-separation after the original treatment. In the remaining ancestral graph each consolidated district must be recoverable from at least one of the supplied kernels, considered separately. This test specializes to generalized ID for joint effects from observation. In that case its failures are precisely the strongly connected hedges of \citet{FA25}. The result extends to interventions and measurements on whole clusters of variables.

We prove the criterion for two distinct semantics of feedback. In a finite modular model every loop has a prescribed solution consistent with its subloops, and we allow the finite alphabets to vary. In a simple real model all clamped subsystems solve uniquely. In the latter class the result concerns kernels almost everywhere under explicit overlap hypotheses. Both qualifications matter. We give an example with a positive observational density but singular conditioning support under intervention. Conversely, on a directed cycle of length at least three with independent private errors, a positive \emph{binary} observational table determines every intervention even with compatible selection among multiple solutions. The unrestricted finite criterion fails on the same graph.

\paragraph{Why several experiments require a new argument.}
In the acyclic setting, identification from observation, conditional identification and identification from experimental kernels have been studied by \citet{SP06,SPIDC,Shp23,KMEK,KEK}. In particular, the single-source test for each individual district is due to \citet[Theorem~1]{KMEK} for acyclic graphs. \citet{KEK} reduce conditional general identification to the joint problem in the same setting. We retain this organization. Our sources report every free variable, an important restriction in view of the incompleteness result of \citet{KNK} for arbitrary experimental marginals.

Acyclic replacement preserves the separation model, but can change the response to cutting a loop. Moreover, independently constructing a counterexample for each experiment would give different model pairs. Instead, for each unsuccessful source we find a set of vertices whose simultaneous presence obstructs recovery. On unions of these sets we implement signed perturbations that cancel by inclusion--exclusion. In Figure~\ref{fig:opening} the four coefficients are $1,-1,-1,1$. They are realized by a term at $B$, returns via $A$ and $C$ separately, and a return via both. Cancellation must hold even on the auxiliary coordinates that implement the returns. In the real construction each return contributes to the \emph{same} Jacobian determinant. In the finite construction we randomize the choice of return and vary the solution rule along it.

To pass from joint to conditional laws we make all these perturbations depend on one private input. We couple this input to an auxiliary set of measurements on the same graph. The key requirement is that the input remain informative about the outcome after conditioning. This is exactly a converse to the graphical Markov property.

\paragraph{Realizing the required dependences.}
We prove Spirtes's conjecture with smooth scalar equations and additive independent Gaussian errors (Theorem~\ref{thm:scalar}). The Jacobian of a return between conditioned vertices supplies the interactions missing from ordinary likelihood factors. A small-noise expansion turns these interactions into nonvanishing conditional covariances. A separate finite realization exploits a degree of freedom in the compatible selection of solutions. These constructions also show that the negative identification examples can be made faithful to their graphs.

We then address the typicality questions of \citet[Remark~2.16]{FM18}, \citet[Section~2.1.4]{MMC}, \citet[Appendix~A.3.2]{MC20}, \citet[Supplement, Definition~A.23 and following discussion]{BFPM} and \citet[Section~7.2]{BFM}. In the space of attainable laws we prove open density in total variation when the spaces of vertices on cycles are uncountable. For real mechanisms, one probability law of arbitrarily small smooth perturbations works at each base point in our class, including noncontractive systems with fixed Gaussian errors.

\paragraph{Scope of earlier completeness statements.}
\citet[Proposition~2]{MC20} establish the graphical equivalence of acyclifications and use it for causal discovery under faithfulness. The completeness argument for directed graphs in \citet[Theorem~1]{AAZ} invokes their faithfulness assumption (Assumption~4). \citet[Section~4.5]{FGV} attribute a completeness statement to \citet{FM17}. The implications in the latter's structural equation results, in particular Remark~4.2.5, give the Markov direction, and their Section~5 lists completeness among the research directions. The finite $p$-separation theorem of \citet{FGV} uses a different law on solutions. We work with the compatible loop rules of \citet{FM18,FM20}. The distinction can affect even the conditional independences of finite models.

For identification, \citet[Remark~G.1]{FM20} discuss reduction to acyclic graphs, including for conditional effects. \citet{FA25} compare applications of graphical rules at two levels of description and give a sufficient obstruction when clusters on cycles have size at least two. Their Section~4 distinguishes the completeness of such comparisons from identification on the underlying mixed graphs. An archived research note \citep{CS26} also states the finite observational sufficiency direction of Corollary~\ref{cor:clusters} for fixed alphabets and clusters of size at least two on cycles. It applies acyclic ID after contracting components when no SC-hedge is present. We work directly on the original graph and construct countermodels matching all supplied kernels, also for singleton clusters.

\section{Models and the identification criterion}\label{sec:criterion}

\subsection{Equations, loops and kernels}
Let $G$ be a finite directed mixed graph with observed vertex set $V$, without self-arrows. Opposite arrows are allowed, as are a directed and a bidirected edge on the same pair. Directed ancestry includes the starting set. Write $G[A]$ for the induced graph on $A$, $\an_A(B)$ for the ancestors of $B$ in $G[A]$, and $\scs_A(v)$ for the strongly connected component of $v$ there. Only directed arrows count for reachability. We call SCCs \emph{blocks} when the graph is understood.

We use standard Borel spaces. The state at $v$ is $T_v$, with generic value $t_v$. For a set $A$, $T_A$ is the corresponding vector. A model may have independent latent roots with specified sets of children. A pair of children of any such root must have a bidirected edge. Private randomness is available at every vertex. Equivalently the graph lists allowed arguments and shared sources. One root per bidirected edge suffices for all the negative results. With prescribed larger root families inducing the same pairs, independent random coordinates for the different edges can be packed into those roots. We suppress additional fixed input nodes, since they can be held fixed throughout the recovery and ignored by the examples.

A \emph{loop} is a nonempty set inducing a strongly connected directed graph, including a singleton. In the modular model of \citet{FM18,FM20} each loop $S$ has a measurable solution rule $g_S$ with inputs the values of its external parents and its incident noises. We use $\pa(S)$ for these parents, including any explicit latent parents but excluding $S$. For $S'\subseteq S$ both loops, the compatibility condition is
\[
 t_S=g_S(t_{\pa(S)})\quad\Longrightarrow\quad
 t_{S'}=g_{S'}(t_{\pa(S')}).
\]
Here the same exogenous draw is used throughout and coordinates in $S\setminus S'$ are fixed at the displayed solution. The singleton rules are the local equations. To solve on any free set $A$, fix the complement and use the rules for the blocks of $G[A]$ in topological order. Restriction to any smaller free set gives its prescribed solution. Indeed each smaller block is contained in a larger block, so compatibility applies successively in the smaller topological order.

In a \emph{simple} model the local equations have unique measurable solutions in each subsystem, for almost every noise draw simultaneously for all exterior settings \citep[Theorem~3.6 and Section~8]{BFPM}. The corresponding rules are compatible almost surely, which suffices for every distributional identity below. Our simple countermodels have uniqueness for every draw. A perfect intervention, also called a clamp, fixes the indicated variables at the supplied values and drops their equations.

Write $P_w$ for the law after fixing $W=w$ and let
\[
 Q[A](dt_A\mid t_{V\setminus A})
 =P\bigl(T_A\in dt_A\mid \doop(T_{V\setminus A}=t_{V\setminus A})\bigr).
\]
A source $A$ reports this whole kernel. In particular $Q[V]$ is the observational law. In a list $\A=(A_1,\ldots,A_k)$ we impose no nesting condition. The target, for disjoint $W,Y,Z$, is
\begin{equation}\label{eq:target}
 P_w(T_Y\in dy\mid T_Z=z).
\end{equation}
We say it is \emph{identified} if two models on the given graph and spaces agreeing on all sources agree on \eqref{eq:target}. We distinguish two conventions.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item\label{it:finite} \textbf{Finite modular models.} Require a strictly positive observational table, whether or not supplied. Compare kernels at every input. Identification is required for every choice of finite alphabets. Compatibility gives positive tables after every clamp, since the noise event realizing any observational cell still realizes its free coordinates after fixing the other coordinates at that cell.
\item\label{it:real} \textbf{Simple real models.} Fix product reference probabilities $\mu_A=\bigotimes_{v\in A}\mu_v$ with each $\mu_v$ equivalent to Lebesgue measure. Each supplied $Q[A_i]$ must be equivalent to $\mu_{A_i}$ for $\mu_{V\setminus A_i}$-almost every input. Require $P_w(T_Z\in\cdot)$ equivalent to $\mu_Z$ for $\mu_W$-almost every $w$. Compare kernels almost everywhere for the product reference on their inputs. This formulation includes the case in which every clamped law has a positive density almost everywhere.
\end{enumerate}
Both conventions test identification on the graph across all admissible source laws. We will exhibit failure on some finite alphabets in \ref{it:finite} and with one real variable per vertex in \ref{it:real}. When using densities in the finite proof, take the reference probabilities uniform. The recovery argument applies also to standard Borel modular systems with the product overlap of \ref{it:real}.

\subsection{Two graph operations}
A walk may repeat vertices. An internal visit is a collider if both edge ends there are arrowheads. For disjoint endpoints outside a conditioning set $Z$, a walk is \emph{$\sigma$-open} if every collider is in $Z$ and at every conditioned noncollider each incident tail on the walk points to a vertex in the same SCC. There is no restriction at an unconditioned noncollider. Write $A\sg_G B\mid Z$ when no such walk connects the two sets. We write $\ind$ for probabilistic independence.

We use the equivalent acyclic test of \citet{FM17,MC20}. Expand each bidirected edge to a fork with a new unobserved root. In each SCC of the expanded directed graph choose any order, replace its internal arrows by the complete acyclic orientation in that order, and give every member all external parents of the component. Retain the original \emph{tail} of each intercomponent arrow. In this collapsed DAG, ordinary $d$-separation on the observed vertices equals $\sigma$-separation in $G$ \citep[Proposition~2]{MC20}. One may use a shared root for a clique it induces, since a passage through that root is exactly a bidirected step between children. The DAG test takes the induced graph on ancestors of the two test sets and the conditioning set, joins parents of each child, forgets directions, and deletes the conditioning vertices. Separation means disconnection. Throughout we delete fixed arguments \emph{before} taking SCCs.

The Markov implication follows by first including all latent roots, solving component by component and disintegrating each component kernel in the chosen order. This gives the collapsed DAG factorization, hence the asserted independence by the DAG global Markov property. In particular it works with independent randomized intervention indicators. At a vertex with such an indicator, an inactive value keeps the original mechanism and an active value clamps the vertex. Within a block, solve on the remaining vertices with the active values supplied. This is a function of the external parents, indicators and incident noises, so the same argument applies. See also \citet[Sections~5--7]{FM20}.

The second operation groups vertices linked by hidden common causes or feedback. A \emph{consolidated district} of $G[A]$ is a connected component under the union of the bidirected edges and the relation of membership in the same SCC of $G[A]$. Write $\D(A)$ for the partition. For $C$ connected in this sense within $G[C]$ and $C\subseteq A$, write $\cdist_A(C)$ for the member containing $C$. Connectivity persists in every superset. Here and below all directed edges between distinct blocks give arrows in their condensation DAG.

\subsection{Decision procedure}

Use $I_z$ for a new root with sole arrow $I_z\to z$. The following test returns a collection of sources for each required district or a certificate that some district cannot be recovered. It uses the single-district recursion of \citet[Algorithm~1]{FM20} with a fresh choice of free graph for each source.
\begin{quote}
\textbf{Exchange.} In $G[V\setminus W]$ adjoin the indicators of all $z\in Z$, obtaining $G^+_W$. Put
\[
 E=\{z\in Z: I_z\sg_{G^+_W}Y\mid Z\},\quad R=Z\setminus E,\quad X=W\cup E.
\]
\textbf{Reduce.} Put $H=\an_{V\setminus X}(Y\cup R)$. Compute $\D(H)$.

\textbf{Test sources.} For each $C\in\D(H)$ try each $A_i$ containing $C$. Start at $D=\cdist_{A_i}(C)$ and repeat:
\begin{enumerate}[label=\arabic*.,leftmargin=1.7em]
\item Put $B=\an_D(C)$.
\item If $B=C$, accept this source for $C$. Otherwise if $B=D$, reject this source for $C$.
\item In the remaining case replace $D$ by $\cdist_B(C)$ and continue.
\end{enumerate}
\textbf{Return success} if every $C$ has at least one accepting source.
\end{quote}
The test uses all of $Z$ when testing an indicator. In the last step one can keep only the first accepting source for each district. A continuing step strictly shrinks $D$. With $n=|V|$ there are at most $kn$ district/source tests of at most $n$ iterations, each implementable in $O(n^2)$ time. After computing SCCs, a walk search remembering the last oriented edge has $O(n^2)$ states and $O(n)$ transitions per state. Thus $O((k+1)n^4)$ operations suffice for the graphical decision, independently of the table sizes.

\Needspace{16\baselineskip}
\begin{theorem}[Conditional general identification]\label{thm:main}
Suppose each source supplies the full joint kernel of all variables it leaves free. The test succeeds if and only if \eqref{eq:target} is identified, with each of the following interpretations separately.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item In positive finite modular models, success gives identification on \emph{every} choice of finite alphabets. Failure gives countermodels on \emph{some} finite alphabets, which may depend on the graph and query.
\item In simple real models with measurable mechanisms, assume the product overlap of convention~\ref{it:real} on the supplied kernels and the target conditioning variables. Identification is up to product-reference null sets of inputs.
\end{enumerate}
In either class, on failure one pair of models agrees on every supplied kernel at every setting. Its remaining laws under all clamps are strictly positive relative to product references, and its target kernels differ on a set of positive input measure.
\end{theorem}

Proposition~\ref{prop:binary} shows why fixing every alphabet to be binary can change the answer in \ref{it:finite}. The scalar real countermodels use Borel isomorphisms, which preserve measurability but can destroy continuity. The smooth constructions in Theorems~\ref{thm:scalar} and \ref{thm:perturb} concern dependence. Completeness within a smooth class is a separate question.

The positive direction is in Section~\ref{sec:recover}. Sections~\ref{sec:separate} and \ref{sec:experiments} construct two ingredients for necessity. An auxiliary measurement detects a private input, and a second collection of measurements hides its effect in all supplied regimes. Section~\ref{sec:conditional} combines them.

\section{Recovery and the single-source obstruction}\label{sec:recover}

\subsection{Exchange of conditions}

\begin{lemma}\label{lem:exchange}
With $E,R,X$ as in the test, one has
\begin{equation}\label{eq:exchange}
 P_w(T_Y\in dy\mid T_E=e,T_R=r)
 =P_{w,e}(T_Y\in dy\mid T_R=r)
\end{equation}
provided the two regimes have the overlap specified below. After deletion of $X$, each remaining indicator $I_r$, $r\in R$, is $\sigma$-connected to $Y$ given $R$. The same set $E$ is obtained by successive eligible exchanges in any order.
\end{lemma}

\begin{proof}
At a fixed treatment value $w$, randomize the indicators in $E$ independently, giving each probability $1/2$ of inactivity and otherwise drawing its clamp value from its reference law. Leave the other indicators inactive. The absence of an open walk from each of these indicators is precisely separation of the set from $Y$ given $Z$. The Markov property therefore gives one conditional kernel of $T_Y$ given $T_Z$ valid in both the all-inactive and all-active regimes. In the latter regime the values of $T_E$ are the chosen clamps. This proves \eqref{eq:exchange} reference-almost everywhere when
\[
 P_w(T_Z\in\cdot)\ \sim\ \mu_Z,\qquad
 \mu_E(de)P_{w,e}(T_R\in dr)\ \sim\ \mu_Z ,
\]
where $\sim$ means mutual absolute continuity. Both conditions hold in the finite case. We verify the second in the continuous success proof and both in the countermodels.

For $r\in R$ take an open walk from $I_r$ to $Y$ before deleting $E$. Every conditioned vertex $u$ visited on this walk lies in $R$. Indeed one can enter it directly by $I_u\to u$ and follow the suffix. If the next edge leaves by a tail at $u$, it already goes to the same SCC. The same reasoning works for any other conditioned $v$ in that SCC, by starting at $I_v$, entering $v$ and following a directed path inside the component to $u$. Thus none of the SCCs needed for an openness test at a conditioned vertex loses a member on deleting $E$. Internal visits to indicator leaves can be erased. Indeed a detour $u\leftarrow I_u\to u$ occurs at a conditioned vertex and any remaining tails there obey the component condition. The walk survives deletion of any subset of $E$. Conversely such deletion cannot open a previously blocked surviving walk, since the remaining conditioning statuses are fixed and SCCs only shrink. This proves maximality.
\end{proof}

\begin{lemma}[Private input]\label{lem:marker}
For any $b\in H$, adjoin a root $M$ whose only child is $b$ to $G[H]$. Then $M$ is $\sigma$-connected to $Y$ given $R$.
\end{lemma}
\begin{proof}
Follow $M\to b$ and a directed route to the first vertex of $Y\cup R$. If it is in $R$, continue with the open suffix from Lemma~\ref{lem:exchange}, replacing the indicator arrow there by the last arrow of the route. Every collider on the walk is conditioned. From any noncollider one can follow arrows along the walk to a collider or an endpoint. Thus all required observed vertices are in $H$, which contains every SCC of $G[V\setminus X]$ it meets.
\end{proof}

\subsection{Products of district kernels}

Write $q[A]$ for the density of $Q[A]$ relative to $\mu_A$, as a function of the full configuration. We give the details of the product step because in combining experiments the law on a union of districts may never have been observed. The relevant factorization in the forward direction is that of \citet[Section~9]{FM20}.

\begin{lemma}\label{lem:product}
Fix $A$ and order the SCCs $B_1,\ldots,B_l$ of $G[A]$ topologically. The following conditions are equivalent, with kernels considered at almost every exterior input:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Q[A]\sim\mu_A$.
\item $Q[D]\sim\mu_D$ for each $D\in\D(A)$.
\end{enumerate}
Under either condition, with $q_i$ the successive conditional densities in $Q[A]$,
\begin{equation}\label{eq:district}
 q[D]=\prod_{i:B_i\subseteq D}q_i(t_{B_i}\mid t_{B_{<i}},t_{V\setminus A}),
 \qquad q[A]=\prod_{D\in\D(A)}q[D],
\end{equation}
where $B_{<i}=\bigcup_{j<i}B_j$.
\end{lemma}

\begin{proof}
Fix exterior values, using Fubini throughout. Group the independent exogenous variables by the district of their children in $A$. No root feeds two such districts. In the ordinary process generate the blocks in order. In the comparison process for $D$, retain the rules for $D$ and replace all other blocks in $A$ by independent draws from their references. The latter joint law is
\[
  \mu_{A\setminus D}(dt_{A\setminus D})\,
  Q[D](dt_D\mid t_{V\setminus D}).
\]
Thus (ii) says that all comparison laws are equivalent to $\mu_A$.

Induct on the prefix of generated blocks. We claim that the ordinary and all comparison prefix laws are equivalent to the prefix reference. Also, given the prefix, the ordinary posterior of the noise groups factors, and each group's posterior equals its posterior in its own comparison. Both claims hold at the empty prefix.

Suppose $B_i$ belongs to $D$. Its solution uses only the prefix, fixed arguments and the $D$ noise group. The joint conditional law of the next block and this group therefore agrees between the ordinary process and the $D$ comparison. By the induction hypothesis these kernels can be compared on the same full-measure set of prefixes. Under (i) the ordinary next-block kernel is equivalent to its reference, and under (ii) the comparison kernel is. Hence both are. Every other comparison uses a fresh reference draw at this step. Disintegration now gives the same posterior update for $D$ in the two processes. In the ordinary process only this group is updated, preserving the product property. The other groups are unchanged in their respective comparisons. This proves the induction.

In the comparison for $D$ the successive densities are $q_i$ at its own blocks and one elsewhere. The first identity follows by disintegration over the replaced coordinates, and the second by the chain rule.
\end{proof}

\begin{proof}[Proof of sufficiency in Theorem~\ref{thm:main}]
For a successful source $A_i$, fix its exterior. When taking ancestors inside a current free set, project to the ancestral coordinates. Their equations use no removed parents, and the marginal is the kernel obtained by fixing the removed coordinates at arbitrary values. This preserves equivalence to the product reference. When passing to a district, use the first identity in \eqref{eq:district}. Starting from $Q[A_i]$ gives $Q[C]$ on success, with overlap at almost every input.

Now apply the reverse direction of Lemma~\ref{lem:product} to $H$. Every external observed parent of $H$ is in $X$, by ancestry. We obtain
\[
 q[H]=\prod_{C\in\D(H)}q[C],\qquad
 p_{w,e}(y,r)=\int q[H]\,d\mu_{H\setminus(Y\cup R)} .
\]
Irrelevant fixed arguments outside $H\cup X$ can be integrated out against their references. The result is positive almost everywhere. Divide by its $Y$ integral and use \eqref{eq:exchange}. This verifies also the active-regime overlap required there.
\end{proof}

\begin{remark}[Graphical rules for positive tables]\label{rem:rules}
The finite recovery can be written with the indicator rules of \citet[Section~7]{FM20} in clamped subsystems, substituting already fixed inputs as constants. Ancestor projection uses insertion of actions on nonancestors. In the chain factor for $B_i$ of $Q[D]$ first drop interventions on later outside blocks, which are nonancestors of the prefix. Then exchange the earlier outside actions, on $L=B_{<i}\setminus D$, for observations. Indeed $B_i\sg I_L\mid B_{<i}$ in the extended graph on $A$. Expand latent forks and collapse. Only the prefix through $i$ and its roots are needed in the ancestral graph. After deleting earlier blocks in the moral graph, an indicator in $I_L$ could reach $B_i$ only through roots connecting the two sides of the district partition. No root feeds both sides, and distinct roots are married only through a common child. This proves the exchange and gives exactly the factor in \eqref{eq:district}.
\end{remark}

\subsection{When only the observational law is supplied}\label{sec:sc}

For disjoint $W,Y$ let $H_0=\an_{V\setminus W}(Y)$. In the \emph{SC-projection} add a bidirected clique on each original SCC, retaining the other edges. An \emph{SC-hedge} is a pair $F'\subseteq F$ of subgraphs of this projection, each connected by its own bidirected edges, with directed parts acyclic and of outdegree at most one. The sets of directed sinks coincide and are contained in $H_0$. The larger graph meets $W$ and the smaller avoids $W$. Edges can be omitted. This is the obstruction of \citet[Definitions~12--13]{FA25}. As in the corrected acyclic hedge criterion \citep{Shp23}, the entire treatment set enters the ancestry condition.

\begin{proposition}\label{prop:hedge}
For $Z=\varnothing$ and $\A=(V)$ the test is the generalized ID algorithm of \citet{FM20}. It fails exactly when there is an SC-hedge.
\end{proposition}
\begin{proof}
In this specialization $H=H_0$ and the recursion is exactly their graph recursion. Each current $D$ is a union of full original SCCs, since both ancestry and district extraction preserve such unions.

If an original SCC meets both $W$ and $H_0$, follow a path in it from $W$ to $H_0$. The edge $w\to v$ after the last treatment has $v\in H_0$. It gives a hedge with the added bidirected edge and the smaller graph just $v$. The district test for $v$ fails since every ancestry step includes $w$.

Otherwise $H_0$ is a union of full SCCs. A failed terminal set $D$ strictly contains $C$ and is ancestral to $C$ in the sense that every member reaches $C$ inside $D$. It meets $W$, since otherwise $D$ would be inside $H_0$ and connected there, forcing $D=C$. Extend a bidirected spanning tree on $C$ to one on $D$ in the projection. At each vertex of $D\setminus C$ choose one arrow decreasing distance to $C$. Take $C$ as the common sinks.

Conversely, still in the second case, every vertex of the smaller forest reaches a sink avoiding $W$, so it lies in $H_0$. Its bidirected connectivity puts it in one $C$. The larger forest lies in the initial $D$, survives each ancestry step by its directed paths to the sinks, and survives district extraction because the retained sets contain whole original SCCs. Its treatment vertex prevents success.
\end{proof}

\section{Realizing graphical connections}\label{sec:separate}

The proof of necessity in Theorem~\ref{thm:main} will use a private root as one endpoint of a dependence. We first solve the realization problem for any endpoints. Throughout this section latent forks may be expanded and their roots included among the vertices of the directed graph.

\subsection{Scalar equations and the conjecture of Spirtes}

\begin{theorem}\label{thm:scalar}
For any finite directed graph $G$ there is a system of smooth scalar equations with additive independent Gaussian errors, contractive also after every clamp, whose conditional independences are exactly the $d$-separations of its collapsed DAG. Every listed parent has positive partial derivative. In particular, if a conditional independence holds for every pseudo-indeterministic structural equation model of \citet[Section~4]{Spi95} on $G$, it is a separation in the collapsed DAG.
\end{theorem}

We take the arrow from an argument to the variable defined by the equation, as in Figure~4 of \citet{Spi95}. The linked cycles in that paper give precisely the nontrivial SCCs. Each internal edge lies on a directed cycle and consecutive edges along a path give overlapping cycles. We construct the counterexample to each extra independence with a global diffeomorphism between noises and states. This proves the conjectured implication using just this subclass.

\paragraph{The graph of noises.}
Fix disjoint vertex sets $X,Y,Z$ and put $U=V\setminus Z$. Let $P_v$ be the inclusive ancestors of $v$ in $G[U]$, and $P_X=\bigcup_{v\in X}P_v$. For $z\in Z$ let $F_z$ consist of the $i\in U$ admitting a directed path to $z$ with all but the last vertex in $U$. Form a simple undirected graph $N$ on $U$ by completing, for each original SCC $C$, the set
\[
 F_C=\bigcup_{z\in C\cap Z}F_z
\]
to a clique. The use of the whole component is essential here.

\begin{lemma}\label{lem:noise}
If $X,Y$ are connected given $Z$ in the collapsed DAG, a component of $N$ meets both $P_X$ and $P_Y$.
\end{lemma}
\begin{proof}
Otherwise color components meeting $P_X$ red, those meeting $P_Y$ blue, and all others grey. For any original component $C$ containing an ancestor in the collapsed DAG of $X\cup Y\cup Z$, the vertices of $(C\cup\pa(C))\cap U$ have one color. Indeed if $C$ meets $Z$, all these vertices can reach a first conditioned vertex inside $C$. Otherwise $C$ can reach a target in the original graph, since intercomponent reachability is preserved. Every displayed vertex can join the same route through $C$. They either feed its first conditioned vertex or all reach the same member of $X$ or $Y$ in $G[U]$.

Every surviving edge of the ancestral moral graph has both ends in such a set, using the component of the child that gave rise to the edge. A path from red to blue is impossible.
\end{proof}

\paragraph{A return map.}
Let $n=|V|\ge1$, $b=1/(4n)$, $A_{ij}=\ip_{\{j\to i\}}$, and consider
\begin{equation}\label{eq:scalar}
 T_i=f_i((AT)_i)+e_i,\qquad f_i(t)=bt+2a_i(1-\cos t),
 \quad |a_i|<b/8,\quad e_i\sim N(0,v_i)
\end{equation}
independently, with $v_i>0$. Each derivative lies between $3b/4$ and $5b/4$. The deterministic part is a strict contraction in the maximum norm even with any coordinates fixed. The residual map has everywhere positive determinant, by scaling its perturbation of the identity continuously to zero. It is bijective by contraction and hence a diffeomorphism. Every error is recovered locally and solving each ancestral subsystem gives dependence only on ancestral errors. Both the state and error densities are positive. These facts check the requirements of \citet[p.~495]{Spi95}.

Set $a_i=0,v_i=\tau^2$ on $U$, and $a_z=a\in(0,b/8),v_z=1$ on $Z$. In coordinates $r=e_U,s=T_Z$ we have
\begin{align*}
 R_0&=(I-bA_{UU})^{-1},& T_U&=R_0r+bR_0 A_{UZ}s,\\
 B&=A_{ZU}R_0,& D&=A_{ZZ}+bA_{ZU}R_0 A_{UZ},\\
 (AT)_Z&=Br+Ds,& e_Z&=s-f_Z(Br+Ds).
\end{align*}
The series for $R_0$ has nonnegative terms. Its entry $(v,i)$ is positive precisely on $i\in P_v$, and $B_{zi}>0$ precisely on $i\in F_z$. Each positive entry $D_{zw}$ records a positive-length route from $w$ to $z$ with intermediate vertices in $U$. Breaking paths at successive visits to $Z$ thus preserves reachability on $Z$. The maximum row sums satisfy $\|R_0\|_\infty\le4/3$, $\|D\|_\infty\le4n/3$. At fixed $r$ the map from $s$ to $e_Z$ is again a diffeomorphism with positive determinant.

At $s=0$ the conditional density of $r$ is proportional to
\begin{align}
 &\exp\left(-\|r\|^2/(2\tau^2)+L(r)\right),\nonumber\\
 L(r)&=-\tfrac12\sum_{z\in Z}f_z((Br)_z)^2
       +\log\det\big(I-\diag(f'_Z(Br))D\big).\label{eq:tilt}
\end{align}
Indeed the derivative here is that of the errors with respect to $s$. At general $s$ the weight on the Gaussian law of $r$ is a bounded continuous Gaussian likelihood times the corresponding bounded positive determinant. Conditional first and second moments of $T_U$ are therefore continuous in $s$ by domination on compact sets. A nonzero covariance at zero detects dependence on a set of positive probability. Empty $Z$ uses the unconditional law.

Order $Z$ by original SCCs. The determinant factors over the diagonal blocks of a block triangular matrix, so $L$ is a sum of clique functions of $N$. It is bounded above, and every derivative has at most polynomial growth by the uniform inverse bound from the row sums. Put $K=\nabla^2 L(0)$ and $Q=D(I-bD)^{-1}$. Then
\begin{equation}\label{eq:hessian}
 K_{ij}=-b^2\sum_z B_{zi}B_{zj}
         -4a^2\sum_{z,w} B_{zi}B_{wj}Q_{zw}Q_{wz}.
\end{equation}
For the second term, $M=\diag(f'_Z(Br))D$ has first derivatives $2a\diag(B_{\cdot i})D$ and zero second derivatives at zero. With $J=(I-bD)^{-1}$ the mixed derivative of the log determinant is $-\tr(J\partial_i M J\partial_j M)$. The series for $Q$ shows that for distinct $z,w$ the product $Q_{zw}Q_{wz}$ is positive precisely within a common SCC. Thus the first sum couples noises reaching the same conditioned vertex and the second couples those reaching different conditioned vertices of one SCC. For distinct $i,j$ the Hessian is strictly negative on edges of $N$ and zero elsewhere.

\begin{lemma}[Leading covariance]\label{lem:cov}
For the density in \eqref{eq:tilt}, if the distance in $N$ from $i$ to $j$ is $d<\infty$, then
\[
 \Cov(r_i,r_j)=\tau^{2+2d}
 \left(\sum_{i=i_0,\ldots,i_d=j\ {\rm shortest}}
    \prod_{\nu=1}^d K_{i_{\nu-1}i_\nu}+o(1)\right).
\]
The term at distance zero is one. Different components are independent.
\end{lemma}
\begin{proof}
Scale $r=\tau\xi$ with independent standard Gaussian coordinates before tilting. Divide the covariance by $\tau^2$ and take the mixed derivative in $u,v$ at zero of
\[
 \log\E\exp\{L(\tau\xi)-L(0)+u\xi_i+v\xi_j\}.
\]
The upper bound and derivative estimates on $L$ permit any fixed finite order of differentiation by Gaussian domination. The constant term is $\ip_{\{i=j\}}$. For distinct endpoints put $P_m=D^mL(0)[\xi,\ldots,\xi]/m!$. The coefficient of $\tau^q$ for $q>0$ equals
\[
 \sum_{\ell=1}^{q}\frac1{\ell!}
 \sum_{\substack{m_1+\dots+m_\ell=q\\m_h\ge1}}
 \kappa(\xi_i,\xi_j,P_{m_1},\ldots,P_{m_\ell}).
\]
Here $\kappa$ is the coefficient of the product of distinct formal marks in the logarithm of the formal exponential moment with one mark per argument. Substitution gives the displayed formula using only finite Taylor coefficients.

Expand multilinearly in monomials. Each monomial is supported in a clique. Disconnected intersection graphs of the supports of all arguments give zero cumulant, by independence and factorization before taking the logarithm. Thus one needs a chain of supports joining the endpoints. Singleton supports can be omitted from such a chain, and each remaining support advances at most one edge. At least $d$ monomials of degree at least two are necessary. At order $2d$ these must be the mixed quadratics of a shortest path, with coefficients the displayed Hessian entries. Their joint cumulant with the endpoint variables is one. Every nonempty proper subcollection has some variable appearing just once, whereas the full product squares each path variable. The $d!$ orders cancel the factorial. Independence between components follows from factorization.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:scalar}]
Choose $x\in X,y\in Y$ with finite minimum distance $d$ between $P_x$ and $P_y$ by Lemma~\ref{lem:noise}. At $s=0$ the covariance of their coordinates is the sum of $\Cov(r_i,r_j)$ with weights $(R_0)_{xi}(R_0)_{yj}>0$ over $P_x\times P_y$. All leading terms have order $\tau^{2+2d}$ and sign $(-1)^d$, by \eqref{eq:hessian}. This proves the required dependence.

For simultaneous realization consider the four integrals of the joint density on $t_Z=0$ with weights $1,t_x,t_y,t_xt_y$. They are real analytic in the connected parameter domain of \eqref{eq:scalar}. Indeed local complexification leaves the determinant bounded for real $t$ and the real parts of $1/v_i$ positive. The residual is $(I-bA)t$ plus a bounded term, so there is a common polynomial times Gaussian majorant. This bound is uniform also for real $t_Z$ in a compact neighborhood of zero. The slice moments are therefore continuous in $t_Z$ for every parameter, so nonvanishing at zero again implies nonvanishing on a set of positive probability. The two-by-two determinant of these slice moments is nonzero somewhere by the preceding calculation. Its nonzero set is open dense and of full Lebesgue measure. Intersect for the finitely many nonseparations and apply the Markov implication.
\end{proof}

\subsection{Finite configurations and loop selection}\label{sec:finite}

In a finite modular model the distribution of a whole block can vary in directions unavailable to its uniquely solvable finite counterparts. We need a local statement about all those directions.

\begin{lemma}[Selection within a block]\label{lem:perm}
Let a directed closed walk of length $m$ visit every vertex of a nonsingleton block. Give each occurrence its own coordinate at that vertex, with alphabet $[q]$ for an even $q>2m$. There are fixed random local equations with a strictly positive block law $\pi$ such that every probability in a neighborhood of $\pi$ can be realized by changing only the full-block solution rule. The desired law may be prescribed separately at each value of external parents and additional incident signals, with the permutation draws and selection seed independent of these inputs. Every proper clamp has unique solutions with full support on the remaining coordinates.
\end{lemma}
\begin{proof}
For each occurrence independently draw a permutation $\rho_i$ uniformly from the identity and the transpositions of $[q]$. With cyclic indices put $x_i=\rho_i(x_{i-1})$. The coordinate cycle breaks into paths under any nonempty clamp, and every transition has all entries positive. At least one symbol is moved by none of the permutations, so every tuple of permutations admits a constant solution. Select uniformly from the solutions with an extra private seed available to the block. Every configuration $x$ has positive mass since at each edge one can take the transposition interchanging its prescribed symbols, or the identity if equal. Every one-coordinate marginal is uniform by symmetry.

Join two configurations if they solve one common tuple of local equations. The preceding tuple joins $x$ to a constant configuration using a symbol absent from $x$. All constants coexist for the identity tuple. Thus the graph is connected. Along a spanning tree the differences of endpoint masses span the zero-sum vectors. For each edge fix a witnessing tuple and implement its desired transfer by changing the conditional selection probabilities, dividing by the tuple probability. Sum the changes for each tuple. Since all initial selection probabilities on solutions are positive and there are finitely many of them, all small transfers are possible. The transfers are linear in the desired change of masses, so the construction is measurable in the prescribed law. Restrictions to proper subsets agree by uniqueness along paths. Rational probabilities may be implemented with finite seeds.
\end{proof}

\Needspace{6\baselineskip}
\begin{corollary}\label{cor:finite}
Each $\sigma$-connection can be witnessed by a positive finite modular model. One such model can be faithful simultaneously for all hard intervention sets and assignments, with the endpoints and conditions restricted to the free variables.
\end{corollary}
\begin{proof}
Expand latent forks. On the collapsed DAG there is a binary witness to each nonseparation. For a self-contained proof apply Theorem~\ref{thm:scalar} on that DAG and the reduction of Lemma~\ref{lem:binary} below to all vertices, including the roots. Keep the roots binary. At each nonsingleton block use the spaces of Lemma~\ref{lem:perm}. Its full conditional table ranges over an open set, independently for every assignment of the external inputs. Singletons have ordinary positive tables.

Conditional independence is a system of polynomial minors in these tables, after summing over the other variables. At least one polynomial is nonzero on the affine row-normalization space. Indeed arbitrary block tables include the binary DAG witness encoded on two states per vertex, using the union of the block's external parents. Choose arbitrary rows at unused inputs. A nonzero polynomial cannot vanish throughout the attainable open set. This proof works also with an explicit private root as one tested endpoint.

For each target of intervention, do the construction on the induced free graph, ignoring arguments from fixed vertices. Give the other vertices independent noise in the full system. The rules extend by taking the appropriate free subsystem together with these independent variables. Take independent products over the finitely many targets and triples, collecting the coordinates at each vertex. Under any clamp the factors remain independent, and conditioning on the other factors' coordinates cannot destroy a dependence in the designated factor. Soundness gives the converse.
\end{proof}

\section{One construction for all experiments}\label{sec:experiments}

Suppose the test fails at $C\in\D(H)$. All our models will have an input $\theta$ at one vertex of $C$. Varying this input will leave every supplied kernel fixed. The effect of the variation on the target joint law will be linear. This extra feature will allow us to choose $\theta$ using a private noise in Section~\ref{sec:conditional}.

\Needspace{10\baselineskip}
\begin{lemma}[A private switch]\label{lem:switch}
There is a vertex $b\in C$ and a family indexed by $\theta\in\{-1,0,1\}$, using the index only as a private input at $b$, with the following properties.
\begin{enumerate}
\item Every $Q[A_i]$ is independent of $\theta$ for every setting of its fixed arguments.
\item At each $X=x$ under intervention the law on $Y\cup R$ has the form
\[
 F_\theta^x=F_0^x+\theta\Delta^x,\qquad \Delta^x\ne0 .
\]
\item All remaining laws under all clamps are strictly positive relative to product references.
\end{enumerate}
There are such families in both model classes of Theorem~\ref{thm:main}.
\end{lemma}

After the proof, Section~\ref{sec:merge} works through a four-vertex example in which two components merge. We first determine which terms must cancel. We then give local implementations on the original graph. It is important that each source records even the coordinates used to transmit information around a loop.

\subsection{A family of obstructions}

Index by $i\in I$ just those sources containing $C$. At the terminal failure in each such source we have
\begin{equation}\label{eq:terminal}
 C\subsetneq D_i\subseteq A_i,\qquad \an_{D_i}(C)=D_i,\qquad \D(D_i)=\{D_i\}.
\end{equation}
Each $D_i$ meets $X$. Otherwise it lies in $H$ by its directed routes to $C$, and its connectivity puts it in $C$. For every subset $j\subseteq I$ define
\[
 U_j=C\cup\bigcup_{i\in j}D_i .
\]
Use separate indices even for coincident unions. All vertices in $U_j$ reach $C$ within it. The union has one consolidated district since the sets share $C$ and their connections persist in the union. For any free set $A$ put
\begin{equation}\label{eq:ie}
 \Lambda(A)=\sum_{j\subseteq I}(-1)^{|j|}\ip_{\{U_j\subseteq A\}}
 =\ip_{\{C\subseteq A\}}\prod_{i\in I}(1-\ip_{\{D_i\subseteq A\}}).
\end{equation}
This coefficient is zero at every source, including those missing a part of $C$, and one at $A=V\setminus X$. If $I$ is empty only $U_\varnothing=C$ is used.

The task is to make a single signed measure acquire coefficient $\Lambda(A)$. Using a different set of output coordinates for every $j$ would generally give a sum of different signed measures and lose the cancellation.

\subsection{Trees over the common district}

Write $\K$ for the SCCs of $G[C]$. Choose $b_K\in K$ for every $K\in\K$. At $b_K$ put a distinguished coordinate $t_K$ with a balanced sign $s_K(t_K)$, the same coordinate for all indices. Fix $K_0\in\K$ and put $b=b_{K_0}$.

For a fixed $j$ let $B_j(K)$ be the SCC of $G[U_j]$ containing $K$. Several $K$'s can lie in the same $B_j(K)$. Write $\Law_j$ for the remaining SCCs, disjoint from $C$. Each $L\in\Law_j$ chooses one outgoing original arrow decreasing block distance to the set of blocks meeting $C$. Its tail carries a sign $s_{j,L}$ in a new group of coordinates used only for $(j,L)$.

Construct a tree $\mathcal T_j$ on $\K\sqcup\Law_j$.
\begin{enumerate}
\item Join the $K$'s by a spanning tree of actual bidirected edges between blocks of $G[C]$.
\item In the bidirected connectivity graph of the SCCs of $G[U_j]$, contract all SCCs meeting $C$ to one vertex. Take a spanning tree and retain the original bidirected edges realizing it. At each endpoint lying in a block meeting $C$, assign the edge to any $K$ in that block.
\end{enumerate}
The second step attaches disjoint trees to the first. An endpoint assigned to $K$ may lie outside $K$ but always lies in $B_j(K)$. Assign directed arrows chosen above and entering a block meeting $C$ in the same way. These assignments specify which group uses an input. They leave its actual position in the graph unchanged.

Put an independent fair sign on each tree edge, visible only at its two original endpoints. Use independent coordinates even when two indices use the same edge. For each tree vertex $N$ let $a_{j,N}$ be the product of its incident latent signs and the $s_{j,L}$ sent by the chosen arrows assigned to it. It is a product of factors available locally at individual vertices in $L$ or $B_j(K)$.

\subsection{The required local laws}

Fix exterior values for a regime with free set $A$. First consider $L\in\Law_j$. Its own coordinates are to have conditional density relative to a positive baseline
\begin{equation}\label{eq:branch}
 1+\varepsilon s_{j,L}a_{j,L}
\end{equation}
when $L\subseteq A$. If any vertex of $L$ is fixed, the remaining coordinates must have a positive law independent of the incoming signals. These groups can be generated in directed order for each $j$, since none of their chosen inputs originate in $\K$. Different indices use separate coordinates.

Next consider $K\in\K$. Its group consists of $t_K$ and auxiliary coordinates on each $B_j(K)$. Conditional on the tree signs and the preceding groups, we require the law
\begin{equation}\label{eq:arms}
 P^0_{K,A}+
 \sum_{j:\,B_j(K)\subseteq A}
    c_{j,K}a_{j,K}s_K(t_K)\,R_{K,A}.
\end{equation}
Here $P^0_{K,A}$ is a positive probability, and $R_{K,A}$ is a single probability common to every term. They can depend on this group's fixed values but are independent of incoming signals and the switch. If the sum is nonempty $s_K$ is balanced under $R_{K,A}$, and if $b_K$ is fixed the sum is empty. The different $K$ groups use independent private noises. These are separate coordinates even where the sets $B_j(K)$ overlap. The only sharing of coordinates between the different returns in \eqref{eq:arms} is the intentional use of $t_K$.

We prove below that all sufficiently small coefficients can be used. The two requirements differ. In \eqref{eq:branch} the signed perturbation must use the baseline measure itself. In \eqref{eq:arms} it need only use the same measure across all choices of $j$. Vertices carrying no coordinate may always be given independent positive noise.

\subsection{Cancellation at the level of full laws}\label{sec:cancel}

Let $n_j=|\K|+|\Law_j|$, $n_*=\max_j n_j$. Take a small rational $\varepsilon>0$ and use
\[
 c_{j,K}=\varepsilon\quad(K\ne K_0),\qquad
 c_{j,K_0}=\theta(-1)^{|j|}\varepsilon^{1+n_*-n_j}.
\]
Expand the product of \eqref{eq:branch} and \eqref{eq:arms} at a fixed configuration before integrating out the tree signs. For a given index $j$ each such sign contributes once at either endpoint that selects its term. A surviving selection must contain both endpoints or neither for every edge. Hence it is empty or the whole tree. This statement includes a tree with a single vertex. Two entire trees cannot be selected together because each factor \eqref{eq:arms} selects at most one index.

The entire tree $j$ is available exactly when $U_j\subseteq A$. Each $s_{j,L}$ then occurs twice, once in \eqref{eq:branch} and once at its chosen child. Its square is one. The resulting measure uses the baselines of \emph{all} groups in \eqref{eq:branch}, including those in other indices, and $R_{K,A}$ for every $K$. Thus the measure factor is common to all surviving nonconstant terms. The scalar coefficient for $j$ is $\theta(-1)^{|j|}\varepsilon^{n_*}$. This use of parity is related to the acyclic hedge construction of \citet[Theorem~4]{SP06}.

For $C\subseteq A$, writing $R_A$ for the product of these reference laws including filler coordinates, we have proved that the law differs from its switch-zero law by
\begin{equation}\label{eq:tiltedmeasure}
 \theta\varepsilon^{n_*}\Lambda(A)
 \left(\prod_{K\in\K}s_K(t_K)\right) R_A .
\end{equation}
For $C\nsubseteq A$ only the switch-zero term survives. This proves the equality required at every source, including all auxiliary coordinates so far.

At $A=V\setminus X$, integrate the signed difference against the product of the distinguished signs. The result is $\theta\varepsilon^{n_*}$. To make this statistic available at $Y\cup R$, take for each $K$ a directed path in $H$ from $b_K$ to the first vertex in $Y\cup R$. Send the sign along the path, at each step multiplying it by a fresh independent sign of mean $\lambda\in(0,1)$. Use a new coordinate at every step, even where paths overlap. In the real case sample uniformly in the half-interval encoding the transmitted sign. A path of length zero uses the sign itself. The product of terminal signs has expectation difference
\[
 \theta\,\lambda^{\text{sum of path lengths}}\varepsilon^{n_*}.
\]
These noisy channels use only original arrows and preserve every source equality. Under any clamp they run in order of step number with supplied coordinates inserted. They also preserve positivity. Marginalization and these common channels are linear in the primary law, proving the affine dependence claimed in Lemma~\ref{lem:switch}.

\subsection{Realization by a sum of returns}\label{sec:circle}

We construct \eqref{eq:arms} first with unique solutions. For fixed $K$ abbreviate $t=t_K$ and $b'=b_K$. All coordinates in the construction are circles $\TT=\RR/\mathbb Z$ with independent uniform private errors. Use
\[
 h(u)=\min(u,1-u)\quad(0\le u\le1)
\]
extended periodically, and $s_K(t)=h'(t)$ with arbitrary signs at the corners.

For every nonsingleton $B_j(K)$ take a directed closed walk visiting all its vertices, starting and ending at $b'$. Give every intermediate occurrence, even an intermediate visit to $b'$, a separate coordinate. The path of coordinates has the form
\[
 t=x_{j,0}\longrightarrow x_{j,1}\longrightarrow\cdots
 \longrightarrow x_{j,\ell_j}\longrightarrow t .
\]
Each step lies on an original arrow. Assign the local factors of $a_{j,K}$ to arrivals at the vertices that see them. Write their products as $\alpha_{j,r}$ at the intermediate arrivals and $\alpha_{j,*}$ at the final one. Empty products are one.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[graph]
\node[vertex] (t) at (0,0) {$t$};
\node[vertex] (u) at (-2.25,0) {$u$};
\node[vertex] (v) at (2.25,0) {$v$};
\node[vertex] (x) at (-1.28,-1.33) {$x$};
\node[vertex] (y) at (1.28,-1.33) {$y$};
\draw[->] (t) to[bend left=19] (u);
\draw[->] (u) to[bend left=19] (t);
\draw[->] (t) to[bend left=19] (v);
\draw[->] (v) to[bend left=19] (t);
\draw[->,pine] (t)--(x);
\draw[->,pine] (x)--(y);
\draw[->,pine] (y)--(t);
\node[font=\small,above=5pt] at (t.north) {at $B$};
\node[font=\small,left=7pt] at (u.west) {at $A$};
\node[font=\small,right=7pt] at (v.east) {at $C$};
\node[font=\small,below=3pt] at (x.south) {at $A$};
\node[font=\small,below=3pt] at (y.south) {at $C$};
\end{tikzpicture}
\caption{Coordinates for Figure~\ref{fig:opening}. The returns $tut$, $tvt$ and $txyt$ use a single coordinate at $B$. Fixing $A$ fixes both $u$ and $x$, cutting the first and third returns. A fourth, local term at $t$ has no return path.}
\label{fig:returns}
\end{figure}

Write $c_{j,K}=d_j\tau_j$ with $d_j>0$ fixed independently of $\theta$, $\tau_j\in\{-1,0,1\}$ and $\sum_j d_j<1$. This is possible for small $\varepsilon$. Only the final equation needs the switch. Use arithmetic modulo one and put
\begin{align*}
 x_{j,1}&=e_{j,1}-d_j\alpha_{j,1}h(t),\\
 x_{j,r}&=e_{j,r}+\alpha_{j,r}x_{j,r-1}\qquad(2\le r\le\ell_j).
\end{align*}
Let $J_1$ index the nonsingleton sets and $J_0$ the singletons. The equation at the common coordinate is
\begin{equation}\label{eq:return}
 t+\sum_{j\in J_0}c_{j,K}a_{j,K}h(t)
 = e_*+\sum_{j\in J_1}\tau_j\alpha_{j,*}x_{j,\ell_j}
 \pmod{1}.
\end{equation}
For $j\in J_0$ all factors of $a_{j,K}$ are available at $b'$. The left side is an increasing degree-one circle homeomorphism since the sum of the slope perturbations is below one. Invert it to obtain a local mechanism using only parents and noise.

If $t$ is fixed, the remaining variables solve along paths. Otherwise substitute the path equations in \eqref{eq:return} and move the singleton perturbations to the right. A cut path has terminal value independent of $t$ after substitution. Each intact return has Lipschitz constant at most $d_j$ in circle distance. Thus the resulting right side is a contraction. Iteration gives unique measurable solutions for every exterior setting.

When $t$ is free, the map from states to errors has a unit triangular path block at fixed $t$. Its determinant is the derivative of $e_*$ with respect to $t$ holding the path errors fixed. Each intact return contributes $c_{j,K}a_{j,K}h'(t)$, each cut return zero. Including the local terms the determinant is
\[
 1+\sum_{j:\,B_j(K)\subseteq A} c_{j,K}a_{j,K}s_K(t).
\]
It is positive. The error map is a bijection, piecewise affine in circle charts. Change of variables gives \eqref{eq:arms} with both reference laws product uniform. For fixed $t$ the triangular calculation gives determinant one. The same construction with just one term, coefficient $\varepsilon$ and distinguished coordinate at the chosen tail gives \eqref{eq:branch}, including the required uniform law after a cut. All calculations are conditional on earlier groups, so no derivative with respect to an earlier sign is used.

\subsection{Finite realization by selecting a return}\label{sec:selection}

First implement \eqref{eq:branch} for $L\in\Law_j$. For a singleton, tilt a fair bit at the chosen tail by the displayed density. Otherwise use a closed walk visiting all of $L$ with an occurrence at that tail. In Lemma~\ref{lem:perm} take $s_{j,L}$ to be a balanced sign of the symbol there. It is balanced under the uniform-selection law $\pi$ by relabeling symmetry. Apply the lemma to select the full-loop law
\[
  (1+\varepsilon s_{j,L}a_{j,L})\,\pi .
\]
This is a small mass-preserving change with respect to $\pi$ itself. After a cut only the original permutation transitions are used, independently of $a_{j,L}$. Thus the baseline in the uncut case is $\pi$ and in the cut case it is the ordinary law along the remaining paths.

For \eqref{eq:arms} use the paths of Section~\ref{sec:circle}. At each $K$ choose one even alphabet $[q]$ with $q>2\max_{j\in J_1}(\ell_j+1)$, or $q=2$ if $J_1$ is empty. Balance $s_K$ under the uniform law. At every intermediate occurrence $x_{j,r}$ apply an independently and uniformly chosen identity or transposition to the predecessor. These transitions have positive probability from every symbol to every symbol.

At $b'$ a private selector chooses one index $j$ with fixed positive rational probabilities $p_j$. If $t$ is fixed the selector has no effect. Otherwise use only the chosen return in the equation at $b'$.
\begin{itemize}
\item For a singleton choice sample $t$ from the uniform law tilted by $1+(c_{j,K}/p_j)a_{j,K}s_K(t)$.
\item For a nonsingleton choice the equation at $b'$ applies another independent uniform identity or transposition to the final coordinate of that path. If the chosen walk is broken, the equations solve along paths. If it is intact, apply the solution rule below. All other paths run forwards from $t$ or the last clamp.
\end{itemize}

For an intact chosen walk let $\pi_j$ be the joint law of $t$ and the intermediate coordinates under uniform selection among the solutions. Let $\nu_j$ be the law obtained by drawing $t$ uniformly and running the path forwards, omitting the return equation. Choose among the solutions to realize the measure
\begin{equation}\label{eq:transfer}
 \pi_j+(c_{j,K}/p_j)a_{j,K}s_K(t)\,\nu_j .
\end{equation}
The added measure has mass zero. By Lemma~\ref{lem:perm} every sufficiently small such transfer can be made, with positive selection probabilities. The finitely many choices allow a common $\varepsilon$. The full walk visits all vertices of $B_j(K)$, so every required signal is available to its solution rule.

To see what is shared across the choices, write $F$ for the free set. Conditional on the incoming signals and the choice $j$, let $P^j_{K,F}$ be the law of the whole group and $P^{j,0}_{K,F}$ its law with the coefficient set to zero. When $t$ is free let $R_{K,F}$ draw $t$ uniformly, then run \emph{all} paths forwards from $t$ or their last clamp, ignoring the returns. We have
\begin{equation}\label{eq:selectordiff}
 p_j(P^j_{K,F}-P^{j,0}_{K,F})=
 \begin{cases}
 c_{j,K}a_{j,K}s_K(t)\,R_{K,F},&B_j(K)\subseteq F,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
For an intact walk the transitions on the other paths extend $\nu_j$ in \eqref{eq:transfer} to $R_{K,F}$. The singleton tilt gives the same extension directly. A cut removes the choice of solution, and fixing $t$ removes its equation altogether. Summing \eqref{eq:selectordiff} gives \eqref{eq:arms} with $P^0_{K,F}=\sum_j p_jP^{j,0}_{K,F}$. The baselines can depend on $j$ because the same $R_{K,F}$ carries every signed term, including its auxiliary coordinates.

\paragraph{Compatibility of the construction.}
Use the same selector and solution seeds under every restriction. With the selector fixed only the chosen path can close a coordinate cycle in this group. If an intact chosen return remains intact under restriction, it has the same inputs and uses the same solution. If it becomes cut, the restriction is the unique path solution. A cut return stays cut under further restriction. When the selector's vertex is absent its equation has been removed.

More generally, for any subsystem first solve the groups in \eqref{eq:branch} in their respective directed orders, then the groups in \eqref{eq:arms}, then the noisy transmissions. A vertex containing several coordinates has a tuple of local outputs, each reading only original parents and incident noises. In a loop rule each required coordinate outside the loop is supplied by an external parent. Under restriction, earlier coordinates retain their solved values or are fixed to them. The preceding compatibility argument therefore applies successively to every group. This proves pointwise loop compatibility in the finite construction and uniqueness for every subsystem in the real one. Positivity follows from the group laws even conditional on the tree signs. Together with \eqref{eq:tiltedmeasure} this proves Lemma~\ref{lem:switch}.\hfill$\square$

\subsection{Two components that merge in one experiment}\label{sec:merge}

\begin{example}\label{ex:merge}
Consider the graph in Table~\ref{tab:merge}, using $V$ here for a single vertex. One experiment fixes $B$ and the other fixes $A$. We want the law of $V$ after fixing both. In the target, $H=C=\{U,V\}$ consists of two singleton components joined by a bidirected edge. Each source is already a terminal obstruction. With $A$ free, $U,V,A$ form one strongly connected component. With $B$ free, $B$ reaches $V$ directly and is joined to $U$ by a bidirected edge. Index the sources by the extra vertex they leave free.

\begin{table}[ht]
\centering
\caption{The two experiments and their four terms. Dashed edges denote shared inputs. The last column gives the coefficient of $s_U s_V R_F$ when the term survives.}
\label{tab:merge}
\begin{minipage}{.30\linewidth}
\centering
\begin{tikzpicture}[graph]
\node[vertex] (u) at (0,0) {$U$};
\node[vertex] (v) at (3.0,0) {$V$};
\node[vertex] (a) at (1.5,1.37) {$A$};
\node[vertex] (b) at (1.5,-1.37) {$B$};
\draw[->] (u)--(v);
\draw[->] (v)--(a);
\draw[->] (a)--(u);
\draw[->] (b)--(v);
\draw[hidden] (u) to[bend left=22] (v);
\draw[hidden] (b)--(u);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.68\linewidth}
\centering
\begin{tabular}{@{}ccccr@{}}
\toprule
$j$ & $n_j$ & $c_{j,U}$ & $c_{j,V}$ & Coefficient\\
\midrule
$\varnothing$ & 2 & $+\theta\varepsilon^2$ & $\varepsilon$ & $+\theta\varepsilon^3$\\
$\{A\}$       & 2 & $-\theta\varepsilon^2$ & $\varepsilon$ & $-\theta\varepsilon^3$\\
$\{B\}$       & 3 & $-\theta\varepsilon$   & $\varepsilon$ & $-\theta\varepsilon^3$\\
$\{A,B\}$     & 3 & $+\theta\varepsilon$   & $\varepsilon$ & $+\theta\varepsilon^3$\\
\bottomrule
\end{tabular}
\end{minipage}
\end{table}

Keep both distinguished signs $s_U,s_V$ even when $A\in j$. In that case the two groups use separate coordinates along $U\to V\to A\to U$ and $V\to A\to U\to V$. For $A\notin j$ both terms are local. Put the switch at $U$.

For each $j$ put a fair sign $G_j$ on $U\leftrightarrow V$. If $B\notin j$, both groups have input $G_j$. If $B\in j$, put a further fair sign $H_j$ on $B\leftrightarrow U$. All these signs are independent. The extra tree vertex $B$ carries a sign $r_j$ with density $1+\varepsilon r_j H_j$ relative to a fair bit and sends it to $V$. Thus
\[
 a_{j,U}=G_j H_j,\qquad a_{j,V}=G_j r_j .
\]
Averaging over $G_j$ forces the two groups to select $j$ together. Averaging over $H_j$ then forces selection of the extra term at $B$, contributing $\varepsilon$ because $r_j^2=1$. This accounts for the different powers in the third column.

Fixing $B$ leaves $H_j$ unpaired for $B\in j$, whatever the fixed signs at $B$. The first two rows cancel. Fixing $A$ cuts both walks for $A\in j$, leaving the first and third rows to cancel. These are equalities of full laws by \eqref{eq:arms}. Fixing both leaves only the first row.

Finally give $V$ a further coordinate $L=s_U N$ along $U\to V$, with $N$ an independent sign of mean $\lambda\in(0,1)$. This common channel preserves both source equalities. Under the joint intervention a statistic of $V$ alone now satisfies
\[
 \E_\theta[s_V L]-\E_0[s_V L]=\theta\lambda\varepsilon^3 .
\]
\end{example}

\section{Passing from joint to conditional effects}\label{sec:conditional}

A difference in the joint law of $(Y,R)$ may change only the marginal of $R$. For example, in $W\rightleftarrows Z\to Y$ with no confounder, $P_w(Y,Z)$ can fail to be identified while $P_w(Y\mid Z)=P(Y\mid Z)$. The exchange in Section~\ref{sec:recover} deals with this example. We show that after maximal exchange there is always a way to make a joint discrepancy change a conditional law.

\begin{proof}[Proof of necessity in Theorem~\ref{thm:main}]
Take $C,b$ and the switched model of Lemma~\ref{lem:switch}. For an unconditional target one can simply compare $\theta=0$ and $\theta=1$. In general, construct a second set of coordinates, on the same vertices, with a private root $M$ at $b$. Denote these auxiliary coordinates at $Y,R$ by $V',S'$ respectively. We claim that a sign $L=L(M)$ can be chosen so that
\begin{equation}\label{eq:detect}
 g(v,s)=\E[L\mid V'=v,S'=s]
 \quad\text{is nonconstant in $v$ for a positive-measure set of $s$.}
\end{equation}

Use only $G[H]$ for the auxiliary construction, with independent filler variables elsewhere. By Lemma~\ref{lem:marker}, the root $M$ is $\sigma$-connected to $Y$ given $R$. Theorem~\ref{thm:scalar} after expansion of the latent forks, or Corollary~\ref{cor:finite} in the finite class, gives $M\nind V'\mid S'$. Some indicator of a measurable set of $M$ detects this dependence by a countable determining class. Rescaling the indicator to a sign gives \eqref{eq:detect}. These models have positive remaining laws under all clamps, in the real case by contraction and change of variables.

In model zero set $\theta=0$. In model one set $\theta=L(M)$. The two coordinate families have independent noises apart from this private input, and the auxiliary mechanisms do not read the switched coordinates. Combine their solution rules conditional on the noises. This preserves modular compatibility or simplicity as appropriate. At any supplied experiment, even after fixing the primitive auxiliary noises, the switched coordinates have exactly the same law in both models by Lemma~\ref{lem:switch}. This proves equality on the full data.

Fix $X=x$ under intervention. Write $u,r$ for the switched coordinates at $Y,R$ and $v,s$ for the corresponding auxiliary ones. Let $f_0,\delta$ be the densities of $F_0^x,\Delta^x$ and $q$ the density of the auxiliary pair. The two joint densities are
\[
 f_0(u,r)q(v,s),\qquad
 f_0(u,r)q(v,s)+\delta(u,r)q(v,s)g(v,s).
\]
Both are strictly positive almost everywhere. Equality of their conditional laws given $(r,s)$ would force their ratio
\[
 1+\frac{\delta(u,r)}{f_0(u,r)}g(v,s)
\]
to be a function of $(r,s)$ alone. For a positive-measure set of $(u,r)$ the coefficient of $g$ is nonzero. Independently, for a positive-measure set of $s$ the function of $v$ varies by \eqref{eq:detect}. Fubini gives a contradiction. The argument works at each fixed $x$. Equation~\eqref{eq:exchange}, with the overlap guaranteed by the construction, transfers the discrepancy to the original query on a set of positive input measure.

At each vertex a finite tuple is one variable. For the real class take product reference probabilities equivalent to the corresponding Lebesgue measures, with uniform references on circles represented by $[0,1)$. Use a bimeasurable probability-preserving isomorphism to a real coordinate with Gaussian reference. For example, transform the coordinates to uniforms, interleave binary digits off null sets, and extend by a Borel bijection on uncountable null remainders. Such remainders can be arranged by first reserving an uncountable Borel null subset of the isomorphism domain and its image. This coordinatewise recoding transports every clamped solution and preserves the source equalities and target discrepancy.
\end{proof}

\begin{example}[Two experiments cutting different cycles]\label{ex:double}
In the right graph of Figure~\ref{fig:opening} we have
\[
 A\rightleftarrows B\rightleftarrows C,\qquad A\to C,
 \qquad D\to B,\qquad D\to Y.
\]
The data are the full kernels after fixing $A$ alone and $C$ alone. For $P_{a,c}(Y\mid B)$, exchange of $B$ fails by the open walk $I_B\to B\leftarrow D\to Y$. The district $\{B\}$ has terminal obstructions $\{B,C\}$ and $\{A,B\}$. For a free set $S$, \eqref{eq:ie} becomes
\[
 \ip_{\{B\in S\}}\big(1-\ip_{\{A\in S\}}-\ip_{\{C\in S\}}
                   +\ip_{\{A\in S\}}\ip_{\{C\in S\}}\big),
\]
where the last term requires both $A$ and $C$ to be free. The four terms are realized by Figure~\ref{fig:returns}. They cancel even in the observational regime.

Use the finite construction with one coordinate $t$ at $B$ before adding the auxiliary measurement. Under the joint clamp its mass is $p_0(t)+\theta\varepsilon s(t)/q$, since there is one common block and the reference at $t$ is uniform. Take independent fair signs $M,D$ and record $B'=MDN_1$ at $B$, with $Y=DN_2$. The independent noise signs $N_i$ have mean $\lambda\in(0,1)$. With $\theta=0$ the conditional mean of $Y$ given $(t,B')$ is zero. With $\theta=M$ it is
\[
 B'\lambda^2\frac{\varepsilon s(t)}{q p_0(t)}.
\]
Indeed $B'$ is fair given $(t,M)$, and $\E[M\mid t]=\varepsilon s(t)/(q p_0(t))$. The two models agree even on the separate marginals of $(t,B')$ and $Y$ in the joint experiment. Their conditional means differ at every cell.
\end{example}

\subsection{Why overlap on the conditioning variables matters}

Even an everywhere positive observational density need not give a useful version of a conditional law on the support reached after a clamp. Consider $W\rightleftarrows Z$ and $W\to Y\leftarrow Z$. Let $W,Z$ take values in $\TT^2$ and let $\xi$ have uniform law there with zero removed from its noise space. Fix a Borel bijection $l:\TT^2\setminus\{0\}\to\TT$. Take independent uniform circle noises $a,b$ independent of $\xi$. Set
\[
 W=Z+\xi,\qquad
 Z=\begin{cases}
 W,&W_1\ne a,\\
 W-l^{-1}(W_2-b),&W_1=a.
 \end{cases}
\]
The first branch is impossible in a simultaneous solution, and the second yields the unique solution $W=(a,b+l(\xi))$, $Z=W-\xi$. Fixing either vertex leaves an explicit equation. Given $\xi$, $W$ is uniform, so observationally $W,Z$ are independent uniforms. After fixing $W=w$ instead, almost surely $a\ne w_1$ and $Z=w$.

Use a fresh standard Gaussian $e$ and set $Y=e$ in one model and $Y=e+\ip_{\{W=Z\}}$ in the other. Their observational laws agree. Under every treatment $w$ their conditional means on the actual conditioning support differ. The graph test with observational data would exchange $Z$ and recover the kernel for fixing both $W,Z$. That kernel is determined only off a reference-null set that may contain the entire diagonal. The example explains the target overlap in convention~\ref{it:real}.

\section{Consequences and boundaries}\label{sec:consequences}

\subsection{Observational identification and clusters}
Theorem~\ref{thm:main} and Proposition~\ref{prop:hedge} answer the failure question in \citet[Remark~9.11]{FM20}. Every failure for an unconditional effect from observation has countermodels even with positive densities. These satisfy in particular the component density requirement of their Theorem~9.10. For a pointwise success statement a support convention matters already on $X\to Y$. Observing only $X=0$ leaves the response at $X=1$ free.

\begin{corollary}\label{cor:clusters}
Partition the variables into nonempty clusters. Suppose the intercluster arrows and bidirected edges are given, the compatible micrographs may be cyclic, and experiments, treatments, conditioning and outcomes all use whole clusters. With the model and overlap conventions of Theorem~\ref{thm:main}, the same criterion on the cluster graph is sound and complete for every list of cluster sizes. For an unconditional effect from observation this gives precisely the SC-hedge criterion, including for singleton clusters.
\end{corollary}
\begin{proof}
For a cluster loop use the subsystem solution on the union of its vertices. It uses only external cluster parents and incident noises, is consistent under restriction and preserves whole-cluster interventions. Thus success gives the same functional for all compatible micrographs. Conversely put the countermodels on one representative per cluster and give the other vertices independent positive noise. Realize the required edges between representatives. The witnesses even share one compatible micrograph. With real vectors in a cluster, products of the reference measures provide the required overlap.
\end{proof}
Here the exogenous roots are independent as in \citet{FM20}. The result addresses the completeness question in \citet[Section~4]{FA25}. Requiring an acyclic micrograph, as in \citet{FAacy}, would exclude some representative constructions.

\subsection{Adding faithfulness}
\begin{corollary}\label{cor:faithfulpairs}
The criterion is unchanged if the two models must be faithful in the observational regime and after every perfect intervention, on the remaining vertices of the induced graph.
\end{corollary}
\begin{proof}
In the finite class take a model from Corollary~\ref{cor:finite}. In the real class for each intervention target take an independent copy of the faithful scalar model on its free graph from Theorem~\ref{thm:scalar}, ignoring the fixed inputs and giving the deleted vertices independent noise. Combine all copies as in Corollary~\ref{cor:finite}. Append this same independent model to both witnesses, vertex by vertex. Independence between the two factors persists under clamps. It gives equality on the enlarged source kernels and preserves the target discrepancy by projection, since conditioning on the extra coordinates leaves the original conditional law unchanged. Every required dependence is present in the faithful factor. Recoding real tuples preserves the conclusion.
\end{proof}
The product step is the data-variable duplication in \citet[Theorem~2 and Appendix~B.2]{Kar26} for acyclic graphs without missing data. Here the new ingredient is the factor faithful simultaneously for all clamped feedback graphs. This argument allows enlargement of state spaces in the finite case.

If every allowed argument must be used by a local equation, add a coordinate at each directed child recording a nonconstant binary function of the parent's primary state with an independent flip of probability in $(0,1/2)$. At each pair of bidirected endpoints add noisy readings of a fresh shared bit. In the real case encode each noisy bit by an independent uniform draw in the corresponding half-interval. The added channels have full support and do not feed back into earlier coordinates. They preserve full source equality. For conditional targets, as the flip probabilities approach $1/2$ the two enlarged target joint laws converge in total variation at each clamp to products with independent readings. On integrating against a common product distribution on the clamp values, a target discrepancy persists for some strictly smaller flip probability. To see this last assertion, mix the two models with a fair label. Equality of the target conditionals is conditional independence of the label and the outcome given the clamp values and the conditioning variables. The latter is closed in total variation by Lemma~\ref{lem:tv} below.

\subsection{Magnitude of nonidentifiability}
For a failed unconditional query the two target laws can be made to have total variation distance greater than $1-\gamma$ for any $\gamma>0$, uniformly in the treatment. Indeed \eqref{eq:tiltedmeasure} and the terminal product statistic give a fixed positive difference in expectation of a statistic bounded by one. Thus the distance is bounded below by some $a>0$. By Cauchy--Schwarz the Hellinger affinity is at most $\sqrt{1-a^2}$. Take $k$ independent copies at the same vertices. At any tuple of treatment values the affinities multiply, and the overlap integral of the minimum of the two densities is bounded above by the affinity. The distance is at least $1-(1-a^2)^{k/2}$. The same product device combines witnesses for finitely many failed queries with the same sources. Projecting to the corresponding factor recovers its discrepancy.

\subsection{A fixed alphabet on a directed cycle}\label{sec:binary}

Consider just the arrows $i-1\to i$ with indices modulo $m$, independent private errors and a strictly positive finite observational table $p$. Write $F_i$ for the random function from predecessor state to output of the singleton equation. Put
\[
 K_i(b\mid a)=\Pr\{F_i(a)=b\},\qquad q(x)=\prod_i K_i(x_i\mid x_{i-1}).
\]
Independence makes $q(x)$ the probability that $x$ solves all equations. Hence $0<p(x)\le q(x)$ and every kernel entry is positive. The sum of $q$ is the expected number of solutions.

\begin{lemma}\label{lem:recovercycle}
For $m\ge3$ the function $q$ determines all the positive stochastic kernels $K_i$.
\end{lemma}
\begin{proof}
For a second factorization let $r_i(a,b)=\log(K'_i(b\mid a)/K_i(b\mid a))$. Then $\sum_i r_i(x_{i-1},x_i)=0$ identically. Mixed differences in $x_{i-1},x_i$ involve only $r_i$, so each $r_i$ splits into two one-variable terms. The two terms at each vertex sum to a constant, with total constant zero. Absorb these constants by telescoping around the cycle to get
\[
 K'_i(b\mid a)=K_i(b\mid a)h_i(b)/h_{i-1}(a),\qquad h_i>0.
\]
Normalization gives $h_{i-1}=K_i h_i$. The product around the cycle is a positive stochastic matrix, whose fixed vectors are constant by the maximum principle. Hence the kernels agree.
\end{proof}

A nonempty clamp leaves directed paths, so its law is determined by the surviving kernels. For finite simple models $p=q$, settling this case for arbitrary alphabets. With compatible selection among multiple solutions, we can still recover $q$ in the binary case.

On a two-cycle, one copy and one flip give inconsistent equations. \citet[Proposition~1]{PC13} use this to rule out independent nondegenerate response bits for the two inputs at both sites. Here independence is across sites. The two responses $F_i(0),F_i(1)$ at one site can be dependent.

\Needspace{6\baselineskip}
\begin{proposition}[Binary cycles]\label{prop:binary}
On a directed cycle with only the cyclic arrows, independent private errors and binary states, a strictly positive observational law determines every perfect intervention in the modular class for $m\ge3$. The conclusion fails for $m=2$.
\end{proposition}
\begin{proof}
Each $F_i$ is constant, identity or flip. A constant anywhere forces a unique solution. Write $\tau_i$ for the probability that $F_i$ is a bijection, and $\tau=\prod_i\tau_i$. If $\tau=0$, the solution is almost surely unique. Otherwise each site has just one possible bijection of positive probability. Indeed, if both were possible, fix supported bijections everywhere else. One of the two choices would compose around the cycle to a flip, contradicting solvability on a positive-probability event.

For $\tau>0$ the composition on the all-bijection event must be the identity. There are exactly two complementary solutions. By relabeling states at individual vertices make every supported bijection the identity. In these labels
\begin{equation}\label{eq:selectionloss}
 q-p\ge0,\qquad \operatorname{supp}(q-p)\subseteq\{0^m,1^m\},\qquad
 \sum_x(q-p)(x)=\tau .
\end{equation}
The last equality counts the one extra solution on the all-bijection event.

\paragraph{Locating the two cells from the observed law.}
Assume $m\ge3$. At the edge $i-1\to i$, fix all other states. In the labels just chosen, $\det K_i=\tau_i>0$, with rows indexed by predecessor state. The corresponding two-by-two slice $Q$ of $q$ is $K_i$ multiplied by positive row and column factors, since no other edge uses both endpoints. Thus $\det Q>0$.

At most one cell of the slice can lose mass. If it is $(a,a)$, then every fixed state is $a$. Write $\bar a=1-a$. The decrease needed to make the determinant zero is
\[
 \frac{\det Q}{Q_{\bar a\bar a}}
 =\left(\prod_{j\ne i} K_j(a\mid a)\right)
   \frac{\tau_i}{K_i(\bar a\mid\bar a)}
 >\tau .
\]
Indeed the row and column scalings at $a$ multiply to the product in parentheses. Each $K_j(a\mid a)$ is at least $\tau_j$, and the denominator is strictly below one. By \eqref{eq:selectionloss} the observed slice still has positive determinant. Undoing the relabeling, the determinant sign tells whether the supported bijection on this edge is identity or flip.

If $\tau=0$, some $F_i$ is almost surely a constant map. Then $p=q$ and every slice at that edge has zero determinant. This distinguishes the two cases from $p$. For two models with the same $p$, either both products equal $p$ or both models admit the same relabeling and the same exceptional pair.

\paragraph{Recovering the missing masses.}
In the latter case define $r_i$ as in Lemma~\ref{lem:recovercycle} and put
\[
 D(x)=\log(q'(x)/q(x))=\sum_i r_i(x_{i-1},x_i).
\]
At any edge the mixed difference of $D$ (diagonal sum minus off-diagonal sum) is the mixed difference of $r_i$, independent of the other coordinates. Setting those coordinates to zero gives $D(0^m)$ and setting them to one gives $D(1^m)$. The two values therefore agree. For $m\ge4$ the other coordinates can also be mixed, giving zero.

For $m=3$, suppose the common value is nonzero and interchange the models to make it $\lambda>0$. Choose positive probability rows $\pi_i=\pi_{i-1}K_i$ cyclically, starting with a stationary law of the product around the cycle. The pair law $\nu_i(a,b)=\pi_{i-1}(a)K_i(b\mid a)$ has marginals $\pi_{i-1},\pi_i$. Since the coefficient of $ab$ in the expansion of $r_i$ in $1,a,b,ab$ is $\lambda$,
\[
 \E_{\nu_i}r_i-\E_{\pi_{i-1}\otimes\pi_i}r_i
 =\lambda\Cov_{\nu_i}(a,b)
 =\lambda\pi_{i-1}(0)\pi_{i-1}(1)\tau_i>0 .
\]
The last equality uses $K_i(1\mid1)-K_i(1\mid0)=\tau_i$. But $\E_{\nu_i}r_i\le0$ by Jensen's inequality applied to the log likelihood ratio in each row. Summing gives $\E_{\otimes_i\pi_i}D<0$, contradicting $D\ge0$. Hence $q=q'$ also for the triangle. Lemma~\ref{lem:recovercycle} now recovers the kernels.

\Needspace{6\baselineskip}
\paragraph{The two-cycle.}
At the two sites independently copy the predecessor with probabilities $s,t\in(0,1)$ respectively and otherwise use a fresh fair bit. When both copy, choose the common bit by a fair private seed at the first site. Every restriction is compatible by uniqueness on the remaining path. The positive table is invariant under simultaneous bit reversal, with agreement probability $1-(1-s)(1-t)/2$. Interchanging $s\ne t$ preserves the table but changes the probability that the second site equals a fixed first site from $(1+t)/2$ to $(1+s)/2$.
\end{proof}

For treatment at one vertex and outcome its successor, the observational algorithm in Section~\ref{sec:criterion} fails on the whole cycle. Proposition~\ref{prop:binary} thus separates the fixed binary question from identification over all finite alphabets under the same loop semantics.

The Gaussian case has a classical ambiguity. \citet[Lemma~9]{DFS} show that on a directed cycle of length $m\ge3$ the linear covariance parametrization generically has two preimages. For an explicit comparison let $P$ be the cyclic predecessor permutation and $a>1$. The real simple systems
\[
 T=aPT+e,\quad e\sim N(0,I),\qquad
 T=a^{-1}PT+e',\quad e'\sim N(0,a^{-2}I)
\]
have the same precision matrix because
$(I-aP)^\top(I-aP)=a^2(I-a^{-1}P)^\top(I-a^{-1}P)$.
Fixing a vertex gives its successor variance $1$ or $a^{-2}$. Thus even on this cycle the finite simple conclusion changes on real spaces.

\section{Typical faithfulness among attainable laws}\label{sec:tv}

Can every model be approximated by faithful ones? Interpolating mechanisms around a cycle can destroy solvability \citep[Section~7.2]{BFM}. We partition each cycle into subsystems that can be solved separately.

A regime fixes any subset at specified values, including the empty intervention. Test faithfulness in the induced free graph. Fix standard Borel spaces with at least two points per vertex and allow arbitrary private randomness and shared roots.

\Needspace{12\baselineskip}
\begin{theorem}\label{thm:tv}
Suppose every vertex on a directed cycle has an uncountable state space. Work throughout either with simple models or with modular models.
\begin{enumerate}
\item Faithful observational laws form a relatively open dense subset of the attainable laws in total variation. Simultaneous faithfulness is open dense for any finite list of regimes and a dense $G_\delta$ for a countable list, in the space of attainable tuples with the product topology.
\item Given a model, any countable list and any probability distribution on regimes, one can approximate the model by models faithful on the list and almost everywhere for that distribution. Their laws converge in total variation at every fixed regime. This also holds for joint laws of any fixed finite collection of regimes sharing an exogenous draw.
\item Suppose all observed spaces are uncountable and $n=|V|\ge2$. Write $P^\rho$ for the original law in regime $\rho$, and $\mathcal I_\rho$ for the union of the conditional independence classes for nonseparated triples there. Use distance $+\infty$ to the empty set. For any sequence of sufficiently small $p_k\downarrow0$, one can choose approximants with laws $P_k^\rho$ satisfying
\[
 \forall\rho\quad d_{\tv}(P_k^\rho,P^\rho)\longrightarrow0,
 \qquad
 \forall k\quad \inf_\rho d_{\tv}(P_k^\rho,\mathcal I_\rho)\ge c p_k^{2n-2}.
\]
On the list and at observation the error is at most $Kp_k$. Both $c,K>0$ depend only on the graph.
\end{enumerate}
\end{theorem}

In part 3 each approximant is faithful in every regime. The dependence bound is uniform in the regime, while the approximation outside the list is pointwise.

\subsection{Two ingredients}
For functions $f,g$ on the two endpoints of a conditional independence, bounded in modulus by one, and a finite measure $P$ on the endpoints and conditions, put
\[
 \Delta_P(f,g;B)=\int_B
  \big(\E_P[fg\mid z]-\E_P[f\mid z]\E_P[g\mid z]\big)\,dP_Z(z).
\]
Set the contrast to zero for the zero measure. We use variation norm $\|\cdot\|_{\rm var}$, twice total variation distance on probabilities.

The closedness assertion in the next lemma is due to \citet[Theorem~1]{Lau24}. We include the quantitative estimate used for the uniform margin.

\begin{lemma}\label{lem:tv}
The contrast is homogeneous and changes by at most $4\|P-P'\|_{\rm var}$. Conditional independence is closed in total variation. In a polynomial mixture of finitely many laws on a simplex, failure of an independence at one parameter implies failure outside a proper polynomial zero set.
\end{lemma}
\begin{proof}
Use a common dominating measure for the two conditioning marginals. Denote the marginal densities weighted by $1,f,g,fg$ by $a,b,c,d$. The integrand becomes $d-bc/a$, with $0/0=0$. On $|b|,|c|\le a$ each partial derivative of $bc/a$ has modulus at most one for $a>0$. Continuity along line segments gives the bound. Conditional independence is the vanishing of all such contrasts. Indicators from countable generating algebras suffice by the monotone class theorem.

For a polynomial mixture take the sum of the component conditioning marginals as reference. Each component density is now bounded by one in modulus. For an indicator test witnessing failure, integrate the pointwise polynomial $ad-bc$ on a fixed set of one strict sign at the given parameter. The resulting polynomial is nonzero there and vanishes at every independence parameter. This is the polynomial interpolation principle of \citet[Section~3]{BFM}.
\end{proof}

\begin{lemma}[Two-state reduction]\label{lem:binary}
For any nonseparation one can retain a simple dependence witness while reducing any vertices off directed cycles to two states. The conclusion includes directed acyclic graphs with all vertices reduced.
\end{lemma}
\begin{proof}
Use Theorem~\ref{thm:scalar} with the latent roots explicit, choosing a witness at the zero slice. Clip the two endpoint functions to bounded continuous functions $f,g$ so the slice moment determinant remains nonzero. Write its matrix as
\[
 M=\int \binom{1}{f(t_x)}(1,\ g(t_y))\,\prod_C k_C .
\]
Here $k_C$ are the component conditional densities, conditioned coordinates are fixed at zero, and we integrate or sum over free coordinates. At a conditioned singleton to be reduced, put probability $\lambda k_v(0\mid\mathrm{pa})$ at zero and the rest at one. For small $\lambda>0$ the two probabilities are strictly positive and the matrix is scaled by $\lambda$.

For a remaining unconditioned singleton $v$, fix $t_v=a$, omit its density and insert a bounded continuous weight $h$ of its parents. Call the resulting matrix $M_a(h)$ and set $A_a=M_a(1)$. Then
\begin{equation}\label{eq:two}
 M=\int M_a(k_v(a\mid\cdot))\,da,\qquad
 A_b=\int M_b(k_v(a\mid\cdot))\,da .
\end{equation}
These integrals are absolute. In the continuous rows left after fixing any discrete choices the residuals are identity minus a contraction up to fixed inputs. The Gaussian factors therefore have an integrable Gaussian bound locally uniform in fixed inputs. The determinants are bounded, and the previously introduced binary kernels are continuous in real parents and bounded by one. The second integral also follows directly by normalization. Every $A_a$ has positive upper left entry.

Suppose all replacements on two states $a,b$ with strictly positive continuous probabilities gave zero determinant, for every distinct $a,b$. Then the whole space
\begin{equation}\label{eq:singular}
 \operatorname{span}\{A_a,A_b,M_a(h)-M_b(h):h\ \text{bounded continuous}\}
\end{equation}
would consist of singular matrices. Indeed probabilities $u+\sum_j s_j h_j$ and their complements are allowed in a neighborhood of $(1/2,0)$ for every finite list of functions. Polynomial identity followed by homogeneity of the determinant gives \eqref{eq:singular}.

A linear space of singular two-by-two matrices containing a rank-one matrix has a common column line or a common row line. Take the given matrix to $E_{11}$ by changes of bases. The lower right entry then vanishes throughout, and the product of the two off-diagonal linear forms is identically zero. Apply this observation first to the span of the $A_a$, singular by pairwise polarization. If two are nonproportional, the type of line is forced. Each difference in \eqref{eq:singular} shares it for nonproportional pairs, hence also for proportional pairs by subtraction through a third index.

If all $A_a$ are proportional, put them on the line of $E_{11}$ and fix $b$. For each $a$ the differences $M_a(h)-M_b(h)$ can use at most one off-diagonal position. If two indices required opposite positions, choose the same $h$ making both entries nonzero by avoiding two proper kernels. Subtraction contradicts \eqref{eq:singular} for that pair. Thus all differences again have a common type. Now \eqref{eq:two} puts $M$ in the same singular space as $A_b$, a contradiction.

Repeat the reduction. The domination above preserves continuity of the real slice moments. The chosen discrete slice has positive mass and nonzero determinant persists on a neighborhood in the remaining real inputs. The new singleton kernels are sampled from private noises, leaving all cyclic equations uniquely solvable. Finally use two points in each prescribed small space and Borel isomorphisms for the uncountable spaces. Extend unused parent inputs by a fixed default.
\end{proof}

\subsection{Solvable interpolation}

\begin{proof}[Proof of Theorem~\ref{thm:tv}, parts 1 and 2]
Give a label $q$ to each pair consisting of an intervention target set and a nonseparated triple in its free graph. There are finitely many, say $m$. At label $q>0$ use a witness of Lemma~\ref{lem:binary} on that free graph, ignoring all inputs from the target and extending by constants there. Label zero is the original model. Take independent noise copies across labels, preserving sharing within each label. At each vertex independently select a label with probabilities $p_0,\ldots,p_m$. If there are no queries the assertions are immediate.

At every uncountable vertex reserve an uncountable Borel set $N_v$ null for the original output marginals in the observational and listed regimes and avoiding all their clamp values. In fact choose pairwise disjoint such sets $N_{v,k}$ for successive approximants. Identify the space with $[0,1]^2$ and choose vertical fibers avoiding atoms of the countably many first-coordinate laws and the specified first coordinates. Split the reserved fiber into $m+1$ uncountable Borel parts. Encode each positive label by a Borel bijection from the vertex space to its part, and label zero by a bijection onto its part together with the complement of the fiber, equal to the identity off the fiber. Every possible input now has a uniquely decoded label and value. Countable vertices output their values directly.

A vertex of label $q$ runs mechanism $q$. It decodes uncountable parents of its own label, replaces other uncountable parents by default values and reads countable parents directly. It then encodes its output as prescribed. Read clamped inputs by the same procedure.

To define the solution of any subsystem, work in component order. A countable vertex is a singleton. Within a component of uncountable vertices, the equations split by label. Each group solves just a subsystem of its label's model at fixed exterior arguments. Indeed each free vertex's label is determined by its noise and every solution must have that output label. This gives uniqueness in the simple class. In the modular class use each group's prescribed subsystem solution. Restricting to a smaller loop leaves same-label inputs fixed to their solved values and differently labeled inputs at the same defaults. Compatibility of the group rules gives the required restriction. These are measurable operations on finitely many partitions.

For a fixed regime the result is a polynomial mixture over label assignments. At $p_q=1$ the corresponding dependence holds for every setting of the specified target, since clamped arguments are ignored and the remaining outputs are injective recodings. Lemma~\ref{lem:tv} excludes a null set of parameters for each regime. Avoid the countable union for the list, and apply Fubini for the prescribed regime law. Measurability follows by using the countable tests and limits of conditional expectations on finite generating partitions.

Let $1-p_0$ tend to zero while moving through the disjoint fibers. Couple the original noises to label zero. For any fixed finite collection of regimes all clamp values eventually avoid the fibers. The probability that any original output lies on them tends to zero by disjointness. Otherwise all solutions agree when all labels are zero. For a listed regime the error probability is at most $n(1-p_0)$ at every step. This proves the simultaneous approximation, even for finite collections of worlds using the same draw. Relative openness for each regime follows from Lemma~\ref{lem:tv} and soundness. The construction proves density also for the countable intersection.
\end{proof}

\subsection{A uniform margin over all clamps}

\begin{proof}[Proof of Theorem~\ref{thm:tv}, part 3]
Set $p_q=p$ for every positive label and $p_0=1-mp$. Use the real witnesses before any binary reduction. Fix a label $q$ and any setting of its target. Let $x,y$ be its witnessing pair, $S=\{x,y\}\cup Z$, $s=|S|$, and $d$ the number of free vertices. Restrict the observed marginal on $S$ to the rectangle on which every coordinate has label $q$, and decode. The resulting subprobability is
\[
 p^s R_p,\qquad
 R_p=\sum_{A\subseteq\text{free}\setminus S}
 p^{|A|}(1-p)^{d-s-|A|}R_A .
\]
Here $R_A$ is the witness marginal on $S$ after solving on $S\cup A$ with default values for all other free inputs. This group ignores clamped arguments. The formula is independent of their values and the original model. Evaluating the polynomial at $p=1$ recovers the full witness.

Use the bounded continuous tests of Lemma~\ref{lem:binary}. The four weighted conditioning densities for the $R_A$ are continuous and locally bounded by the same Gaussian estimates. Their determinant for $R_p$ is polynomial in $p$ of degree at most $2(d-s)$, nonzero at $p=1,z=0$. Take its lowest power $j$ with coefficient not identically zero. On a compact ball of positive volume that coefficient has one strict sign and modulus bounded below. For small $p$ the determinant has that sign and modulus at least $c_1p^j$ there. The conditioning density is positive and uniformly bounded above on the ball. For empty $Z$ use mass one at the unique point. The absolute contrast on the ball is therefore at least $c_2 p^{s+j}$, where $s+j\le2d-s\le2n-2$.

Conditional independence implies zero contrast even after the rectangle restriction, which restricts the two conditional factors separately. Marginalization, restriction and decoding contract variation norm. Apply Lemma~\ref{lem:tv} and take common constants over the finitely many labels. Take $p=p_k$ on the $k$th reserved fibers. The coupling above gives convergence for each fixed regime and the bound $nm p_k$ on the list and at observation.
\end{proof}

\paragraph{A countable feedback coordinate.}
Take $X\to Z\rightleftarrows W\leftarrow Y$ with independent private noises. If $Z$ has countable support, every simple model has $X\ind Y\mid Z,W$, although the vertices are connected in the collapsed graph. For fixed $z$ let $W_z$ be the solution after clamping $Z=z$. By uniqueness,
\[
 \{Z=z\}=\{f_Z(X,W_z,e_Z)=z\},\qquad W=W_z\ \text{on this event}.
\]
Thus the sublaw at $z$ equals
\[
 P_X(dx)\,P_{Y,W_z}(dy,dw)\,\Pr\{f_Z(x,w,e_Z)=z\}.
\]
Disintegrate at $w$ and sum over the countable support. Even one countable coordinate can force this extra independence. Compare the discrete results of \citet{FM17} and the finite cycle in \citet[Section~4.5]{FGV}.

\section{Perturbing the mechanisms}\label{sec:perturb}

The preceding interpolation allows arbitrary measurable changes to the equations. We finish with a different notion of typicality which keeps the error distributions fixed. In particular we can stay within additive models.

Use real coordinates, retaining a real latent root for each allowed common source. Write $t$ for all coordinates including roots and use independent $N(0,1)$ errors in equations $r_i(t)=e_i$. Root rows are fixed at $r_\ell(t)=t_\ell$. For each observed vertex prescribe either of the following spaces of globally Lipschitz rows:
\[
 r_i(t)=t_i-F_i(t_{\pa(i)})\qquad\text{or}\qquad
 r_i(t)=R_i(t_i,t_{\pa(i)}).
\]
The norm on differences is the sum of $|h_i(0)|+\Lip(h_i)$ over the rows. In particular additive rows admit only changes depending on parents. Let $\U$ consist of systems for which there is $c>0$ such that for every subset $J$ of coordinates
\begin{equation}\label{eq:lower}
 \|r_J(t)-r_J(t')\|\ \ge c\|t_J-t'_J\|
 \qquad\text{when }t_{J^c}=t'_{J^c}.
\end{equation}
Use Euclidean norms. This is an open class. Each clamped map is a bi-Lipschitz homeomorphism onto the corresponding Euclidean space by invariance of domain and closedness of the image. The inverses are jointly Lipschitz in the errors and exterior settings by \eqref{eq:lower}. In particular singleton rows give local equations and the larger sets give simplicity. This class contains strict additive contractions in a weighted maximum norm and also systems such as $r_1=t_1-2t_2$, $r_2=t_2-2t_1$.

\Needspace{10\baselineskip}
\begin{theorem}\label{thm:perturb}
For each fixed regime the faithful mechanisms are open dense in $\U$. For each nonseparated triple there is a choice of endpoints $x,y$, depending only on the free graph and the triple, with the following property. Let $\mathcal G_\rho$ be the property that in regime $\rho$, for all these choices,
\[
 \Cov(T_x,T_y\mid T_Z=z)\ne0\qquad\text{for Lebesgue-a.e. }z .
\]
For every $\varepsilon>0$ there is a probability law $\Pi$ supported on a compact set of smooth bounded perturbations of norm below $\varepsilon$ respecting the row spaces. For every base system $r$ in the ambient row spaces,
\[
 \Pi\{\eta : r+\eta\in\U\ \text{and}\ \mathcal G_\rho
            \text{ fails for }r+\eta\}=0 .
\]
The law is common to all bases and regimes. The exceptional set of draws may depend on both $r$ and $\rho$.

For each base, one draw works almost surely on a prescribed countable list of regimes and at almost every regime under a prescribed probability law, whenever $r+\eta\in\U$. For $C^1$ bases one may also prescribe countably many individual regime and slice pairs, using continuous versions. The perturbations can be made arbitrarily small in any fixed finite number of uniform derivative norms.
\end{theorem}

We first show that vanishing of a slice covariance under all smooth shifts would persist at nearby linear systems. The linear systems need not have the determinant sign of our witness in Section~\ref{sec:separate}. We pass between signs by a polynomial identity. Finally we turn the existence of a shift at almost every slice into an almost sure statement for one perturbation law.

\subsection{Signed slice integrals}
Fix a regime. Substitute the clamped values, delete their rows and use $t$ and $r$ for the remaining coordinates and rows, including the latent roots. Take derivatives only in these remaining coordinates. An allowed direction is zero on roots and uses just the permitted arguments in each observed row. Support conditions on a direction always refer to each row's own argument space. A compactly supported smooth direction in the reduced arguments extends to one in the original arguments by multiplying by bumps equal to one at the clamped values. Choose the endpoints from Lemma~\ref{lem:noise} in the reduced graph. Write $t=(w,z)$ with $z=t_Z$ and put
\begin{align*}
 J_b(r,z)&=\int b(t)\exp(-\|r(t)\|^2/2)\det Dr(t)\,dw,\qquad
 b=1,t_x,t_y,t_xt_y,\\
 H(r,z)&=J_1 J_{t_xt_y}-J_{t_x}J_{t_y}.
\end{align*}
Use the a.e. derivatives of Lipschitz functions. In $\U$ the determinant has constant sign almost everywhere. Indeed a homeomorphism of Euclidean space has constant local degree, and at a differentiability point the derivative is invertible by \eqref{eq:lower}. On a sufficiently small sphere the linearization gives a homotopy avoiding the image of the center, so the sign equals that degree. By bi-Lipschitz change of variables $H/J_1^2$ is the conditional covariance a.e. In the $C^1$ case the slice moments are continuous and $J_1$ never vanishes.

For auxiliary Lipschitz systems keep the signed determinant and require only the growth bound $\|r(t)\|\ge c'\|t\|-C$, $c'>0$. For any finite list of bounded Lipschitz perturbations, $H$ is entire in their coefficients for almost every $z$. Complexify the sum of squares without conjugation. On compact parameter sets the imaginary parts are bounded and the real parts retain the lower growth bound up to a constant. The determinant is polynomial with bounded coefficients. Gaussian domination proves the assertion. With $C^1$ rows and directions this holds on every slice.

For a Borel set $E$ of positive Lebesgue measure in the slice space consider the property
\[
 \mathcal P_E(r):\qquad
 H(r+h,z)=0\ \text{for a.e. }z\in E
 \quad\text{for each allowed compactly supported smooth }h.
\]
In the $C^1$ version take $E$ to be the prescribed point and require equality there. For empty conditioning the slice space is a single point of mass one. We show that no $r\in\U$ has this property.

\begin{lemma}[Stability of slice identities]\label{lem:stability}
Within the auxiliary class with lower linear growth, $\mathcal P_E$ passes to limits under a common growth bound, a common Lipschitz bound and a.e. convergence of values and first derivatives. It is also preserved by adding any bounded Lipschitz direction. In the point version use local $C^1$ convergence and bounded $C^1$ Lipschitz directions.
\end{lemma}
\begin{proof}
Fix a test shift $h$. If $r_k$ is the sequence in the first assertion, then
\[
 \|r_k(t)+h(t)\|\ge c'\|t\|-C-\|h\|_\infty,\qquad
 |\det D(r_k+h)(t)|\le(\sup_k\Lip(r_k)+\Lip(h))^{\dim t}
\]
almost everywhere. On each slice the four absolute integrands are bounded by
$C_z(1+\|w\|^2)\exp(-a\|w\|^2)$ for some $a>0$ independent of $k$. By Fubini, for almost every $z$ the convergence and bounds hold for almost every $w$. Intersect this set of slices in $E$ with the countably many full-measure sets for the identities at $r_k+h$. Dominated convergence gives all four moment limits, hence the identity at $r+h$. The exceptional set can depend on $h$.

For a bounded Lipschitz addition $g$, multiply each row by a smooth cutoff equal to one on the ball of radius $k$ and zero outside radius $2k$, with gradient $O(1/k)$. Mollify at scale $1/k$. The resulting $g_k$ have uniform value and Lipschitz bounds. Locally their derivatives eventually coincide with the mollifications of the weak derivatives of $g$, so converge at Lebesgue points. Null sets in row arguments pull back to null sets in the full space by Fubini. Keep constant rows in zero arguments unchanged. Now $\mathcal P_E(r+g_k)$ holds by testing $r$ with $g_k+h$, and the first assertion applies since $g_k$ are uniformly bounded. For $C^1$ additions the approximation is locally $C^1$, giving the same limits on the specified slice.
\end{proof}

\subsection{Transport to linear rows}
Suppose $r\in\U$ satisfies $\mathcal P_E$. Choose a differentiability point $t_0$ which is a Lebesgue point of $Dr$ and put $q(t)=r(t_0+t)-r(t_0)$. This change is bounded Lipschitz and respects all row restrictions. For $\lambda\ge1$ put $q_\lambda(t)=\lambda q(t/\lambda)$. These systems have the same Lipschitz bound $L$ and lower bound \eqref{eq:lower}. For $\mu\ge\lambda$,
\[
 \|q_\mu(t)-q_\lambda(t)\|\le 2L(\mu/\lambda-1)\|t\|.
\]
Choose $\rho>1$ with $2L(\rho-1)<c/2$. To pass from $\mathcal P_E(q_\lambda)$ to $\mathcal P_E(q_{\rho\lambda})$, cut off each row of the difference at radii $R$ to $2R$ in its allowed arguments, using cutoffs between zero and one with gradient $O(1/R)$. The truncated differences are bounded Lipschitz directions with uniform Lipschitz constants, since each row vanishes at zero and grows at most linearly in its own arguments. Their vector norms are at most $c\|t\|/2$, so the intermediate systems retain a common lower growth bound. For each fixed $R$ the addition preserves $\mathcal P_E$ by Lemma~\ref{lem:stability}. On each compact set the cutoff is eventually one, so the limit assertion of the lemma applies as $R\to\infty$.

Iterate to $\lambda=\rho^k$. The values converge locally uniformly to $Bt$ with $B=Dr(t_0)$, and the derivatives converge in local $L^1$ by the Lebesgue point property, hence almost everywhere along a subsequence. For $C^1$ rows convergence is local in $C^1$. We obtain $\mathcal P_E(Bt)$. By \eqref{eq:lower}, $\|Bt\|\ge c\|t\|$. Apply the same cutoffs to $(B'-B)t$ with $\|B'-B\|<c/2$ in operator norm, preserving the row pattern, the fixed unit coefficients and the root rows. This gives $\mathcal P_E(B't)$ on a relatively open ball in the free matrix entries.

\subsection{Crossing determinant signs}

\paragraph{Cut off before expanding.}
Fix $B'$ in the open ball and an allowed vector of polynomial directions $P$, zero on roots. For integer $R\ge1$ cut off $P$ in each row's arguments as above to obtain $P_R$. On a common full-measure subset of $E$, $H(B't+uP_R,z)$ vanishes for all integer radii and rational $u$. Entire dependence on $u$ gives vanishing of every Taylor coefficient there.

We now remove the cutoff at each fixed order. Write
\begin{equation}\label{eq:rational}
 C_j(B',P,z)=[u^j]\,\frac{H(B't+uP(t),z)}{J_1(B't,z)^2}
\end{equation}
for the \emph{formal} coefficient obtained by expanding the integrands at zero and then integrating. Only the cutoff expressions have so far been evaluated at nonzero $u$. To compute \eqref{eq:rational}, each moment is divided by the same unperturbed $J_1(B't,z)$. Its coefficient of order $l$ is the expectation of $b(t)G_l(t)$ under the probability on $w$ proportional to $\exp(-\|B't\|^2/2)$, where
\[
 G_l(t)=[u^l]\exp\!\left(-u\langle B't,P(t)\rangle
                -\tfrac12u^2\|P(t)\|^2\right)
        \frac{\det(B'+uDP(t))}{\det B'} .
\]
This follows by factoring the unperturbed exponential and the signed determinant out of the integrand. With $P_R$ in place of $P$, the functions and their derivatives have polynomial bounds independent of $R$ by the cutoff gradient bound. For fixed $l$ only finitely many products enter $G_l$, so a polynomial times the base Gaussian dominates each integral. Dominated convergence and the finite convolution of the two moment series in each product give $C_j(B',P,z)=0$ for almost every $z\in E$.

\paragraph{Continue the coefficients in the matrix entries.}
Write $B'=[M\ N]$ in $(w,z)$ columns. The Gaussian above has covariance and mean
\[
 \Sigma=(M^\top M)^{-1},\qquad m_z=-\Sigma M^\top Nz .
\]
Each $G_l$ is polynomial in $t$ with coefficients rational in $B'$. Gaussian polynomial moments are polynomial in the entries of $\Sigma$ and $m_z$. Thus $C_j$ is polynomial in $z$, and its only possible denominators are powers of $\det B'$ and $\det(M^\top M)$. Both are nonzero for every invertible $B'$.

For each $B'$ in the ball, vanishing on a set of positive measure gives vanishing for every $z$. In the point version keep only the prescribed $z$ throughout. Now fix $z$ and clear the denominators. A polynomial in the free entries of $B'$ vanishes on an open ball, so it vanishes identically. This proves the identity for every invertible matrix of the pattern, including matrices of the opposite determinant sign.

\paragraph{Evaluate at a dependence witness.}
Take the zero-slice witness \eqref{eq:scalar} for the chosen endpoints in the reduced graph. For $S=\diag(\sqrt{v_i})$ replace the states by $S^{-1}T$ and divide the equations by the corresponding standard deviations. This gives standard errors, linear part
$B_*=S^{-1}(I-bA)S$ and a bounded trigonometric correction. The root rows are unchanged. Translate these new states by a vector equal to the desired $z$ on $Z$ and zero elsewhere. The resulting residual has the form $B_*t+h_*(t)$ with allowed constant and trigonometric terms. Its conditional covariance at $z$ is the original one at zero divided by $\sqrt{v_xv_y}$, hence is nonzero.

Replace the trigonometric terms in $h_*$ by Taylor polynomials. The polynomials and their first derivatives are bounded by $Ce^{C\|t\|}$ uniformly in truncation order, by absolute summation of the exponential series. At each fixed coefficient order this again gives Gaussian domination. Applying \eqref{eq:rational} to the polynomials at $B_*$ and taking limits gives vanishing of all coefficients for $h_*$. Now $h_*$ is bounded Lipschitz, so the actual function $u\mapsto H(B_*t+u h_*(t),z)$ is entire. Vanishing at $u=1$ contradicts the witness. This rules out $\mathcal P_E$.

\subsection{A single perturbation law}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:perturb}]
We construct the law independently of the base and regime. Choose smooth compactly supported directions $h_j$ dense among such directions for the uniform $C^1$ norm, by separability on each compact box in the original row arguments. Use the sum of the uniform bounds on values and first derivatives as the $C^1$ norm, so it controls the row norm. Put
\[
 \eta(u)=\sum_{j\ge1}\alpha_j u_j h_j,\qquad
 \Pi=\Law(\eta(U)),\qquad U_j\ \text{independent uniform on }[-1,1].
\]
Choose $\alpha_j>0$ with $\sum_j\alpha_j\|h_j\|_{C^1}<\varepsilon$ and summable bounds for every higher derivative. For instance impose bounds $2^{-j}$ through order $j$ on the $j$th term as well as any prescribed finite list of smaller summable bounds. The series is smooth and the map from the compact product cube into the row norm is continuous.

\paragraph{Find a direction at each relevant slice.}
Fix $r$ and $\rho$. If the cube contains a point $u^0$ with $r_0=r+\eta(u^0)\in\U$, choose one. Otherwise the exceptional event is empty. Fix a nonseparated triple. On a common full-measure set of slices $r_0$ is differentiable for almost every $w$. On each such slice $H(r_0+h,z)$ is continuous in the uniform $C^1$ norm of the shift, by the Gaussian bound. Consequently
\[
 \text{for almost every }z\quad
 \text{there exists }j\text{ with }H(r_0+h_j,z)\ne0 .
\]
Indeed, on a positive-measure common zero set $E$, continuity and density would give the identity for every smooth test shift. Any reduced test extends to the original arguments, yielding the excluded property $\mathcal P_E(r_0)$. The same argument works at the prescribed point for a $C^1$ base.

\paragraph{Condition on the tail.}
Fix such a $z$ and $j$. For $k\ge j$ take the first $k$ coefficients of $u^0$ and increase the $j$th by $1/\alpha_j$. Denote this finite vector by $v$. For every tail $u_{>k}$ in the cube,
\[
 \big\|\eta(v,u_{>k})-\eta(u^0)-h_j\big\|_{C^1}
 \le 2\sum_{i>k}\alpha_i\|h_i\|_{C^1}.
\]
Thus a single sufficiently large $k$ gives nonzero $H$ at this head for every tail. For a fixed tail, $H(r+\eta(\cdot,u_{>k}),z)$ is entire in the first $k$ coefficients since the base differs from $r_0$ by a bounded smooth shift. Its value at $v$, possibly outside the sampling cube, proves it is nontrivial. Its real zero set is Lebesgue null. Independence and the density of the random head give probability zero for vanishing, first conditionally on the tail and then unconditionally.

\paragraph{Simultaneous regimes.}
Fubini in the slice and the draw now gives almost sure nonvanishing for almost every slice. Intersect over the finitely many triples. On membership in $\U$ these signed tests detect the conditional covariances. For measurability, take derivatives by a fixed sequence of difference quotients in the remaining coordinates, with zero for missing limits. This gives Borel versions of the integrands jointly in the clamp values, slice and draw. The growth bound follows from $r_0$ and bounded shifts at every fixed clamp. Fubini in the prescribed regime law and countable intersection for the list prove the simultaneous claim for this $r$. In the point version intersect the probability-one events for the prescribed pairs.

\paragraph{Openness and density.}
Convergence in the row norm within $\U$ gives convergence in total variation at each fixed regime. Restricted values converge locally uniformly, derivatives converge a.e. by the Lipschitz bound on differences and a Gaussian majorant applies locally in parameter space. Lemma~\ref{lem:tv} and soundness give openness. Arbitrarily small perturbations give density.
\end{proof}

\paragraph{Acknowledgments.}
Comments on an earlier draft supplied the graph in Example~\ref{ex:merge} and a proof of the binary result for cycles of length at least five, including the complementary-pair observation in \eqref{eq:selectionloss}.
\clearpage
\phantomsection

\end{document}